\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\AC}{\mathrm{AC}}
\newcommand{\SAC}{\mathrm{SAC}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\sign}{\operatorname{sign}}
\newcommand{\tr}{^{\mathsf{T}}}
\newcommand{\one}{\mathbf{1}}

\begin{document}
\title[Signed cyclic counts and commutator powers]{Signed cyclic counts and the cost of commutator powers}
\author{Fereydoun Memarzanjany}

\date{2 January 2027}

\begin{abstract}
In a free group, charge only multiplications of distinct rows. Inversions and arbitrary conjugations are free. Stable paths also allow free insertion and deletion of isolated generator--relator pairs. For rank at least two and $m\ge1$, the maximum absolute signed cyclic count of a two-letter word on distinct generators among tuples with identity exponent matrix within $2m$ products of the ordered basis is $4F_{m+2}-5$, where $F_0=0$ and $F_1=1$. A rank-two family $A_m$ attains this maximum at ordinary and stable distance $2m$. For $P_N=(x[x,y]^N,y)$ both distances vanish at $N=0$. For positive integers $N$ tending to infinity the ordinary distance is $4\log_{\varphi}N+O(1)$, where $\varphi=(1+\sqrt{5})/2$, and the stable distance is $\Theta(\log N)$. On either family with the basis, total variation contraction by $\eta<1$ forces slide-count tail probabilities whose supremum over inputs has limit at least $1-\eta$ as the slide threshold grows.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

When can one reduce the relators of a balanced presentation of the trivial group to its generators? Andrews and Curtis~\cite[pp.~192--193]{AndrewsCurtis1965} asked this for Nielsen operations and conjugations. They recorded their referee's suggestion of adding and removing a generator with its own relator. We specify the order of the rows, the allowed moves and the prices in Definition~\ref{def:states-metrics}. For example, a row interchange, allowed in the original formulation, can be implemented at finite cost by sending $(u,v)$ successively to $(uv,v)$, $(uv,u^{-1})$, $(v,u^{-1})$ and $(v,u)$. The middle two products use $v(uv)^{-1}$ and $u^{-1}(uv)$, with left multiplication implemented below. This changes prices even when reachability agrees.

We measure the minimum number of multiplications in a path between two tuples. Each multiplication adds one row of the exponent matrix to another, while inversion changes a sign. The exponent matrix alone gives zero lower bound between two tuples with the same matrix. Our examples show how large the true distance can be even when both matrices are the identity.

This paper studies the multiplication cost (or \emph{slide cost}) of balanced tuples with $E_R=I_r$ when row inversions, arbitrary row conjugations, and---in the stable metric---isolated singleton insertions and deletions have cost zero. We address three distinct quantitative problems under these move prices and keep their conclusions separated throughout:
\begin{enumerate}
\item \emph{The exact cyclic-count extremum at identity exponent matrix.} Using homogenized two-letter Brooks subword counts~\cite[Section~3.4]{FournierFacio2020}, we determine the exact maximum absolute signed cyclic count of a two-letter subword on distinct generators over all rank-$r$ tuples ($r\ge 2$) with $E_R=I_r$ within $2m$ slides of $O_r$ ($m\ge 1$). Both endpoints constrain amplification of defects along a path, and starting from singletons forces an additional integer loss of one unit, yielding $4F_{m+2}-5$. An explicit rank-two family $A_m$ built by noncancelling conjugations realizes this value and therefore has both ordinary and stable slide distance equal to $2m$.
\item \emph{Ordinary and stable slide asymptotics for commutator powers.} The natural commutator-power family $P_N=(x[x,y]^N,y)\in F(x,y)^2$ has $E_{P_N}=I_2$ and two-letter cyclic count $N$, so the extremal envelope above implies only a $2\log_\varphi N+O(1)$ lower bound while naive iteration uses $2N$ slides. Separating $N=0$ (where $P_0=O_2$ has distance zero) from $N\ge 1$, we prove that the ordinary slide distance satisfies $d_{\AC}(O_2,P_N)=4\log_\varphi N+O(1)$ with $\varphi=(1+\sqrt{5})/2$, whereas the unrestricted stable slide distance satisfies $d_{\SAC}(O_2,P_N)=\Theta(\log N)$. The ordinary upper bound combines commutator-preserving linear lifts with affine defect shifts along greedy Fibonacci digits~\cite{Zeckendorf1972}, expressed entirely through explicit group conjugations without visible-substring assumptions. The matching $4\log_\varphi N-O(1)$ ordinary lower bound decomposes the reverse $\SL_2(\Z)$ suffix walk at horizontal-column vertices into unit-slope blocks and bounds each block by a midpoint retained-column Fibonacci sum against the punctured-torus rotation quasimorphism~\cite[Section~4.2.5, Lemma~4.74]{Calegari2009}. Exact integer minima for general $N\ge 1$ and the sharp base-$\varphi$ leading constant for stable paths (which our bounds place in $[2,4]$) remain unresolved.
\item \emph{Consequences for randomized legal reduction rules.} On either family together with $O_2$, suppose every endpoint law is within total variation distance $\eta<1$ of the law from $O_2$. For every $\delta>0$, the probability of paying at least the distance lower bound minus a fixed constant is at least $1-\eta-\delta$, simultaneously for all inputs. We prove this with a test on a ball about $O_2$ and explain the connection with Dobrushin contraction.
\end{enumerate}

\subsection{Definitions and main results}\label{subsec:results}

We include zero in $\N$. Fix a countably infinite supply $\mathcal{V}$ of generator symbols. For a finite ordered list $X=(x_1,\dots,x_r)$ of distinct symbols in $\mathcal{V}$ ($r\ge 1$), write $F(X)$ for the free group on $\{x_1,\dots,x_r\}$, represent each element of $F(X)$ by its freely reduced word over $\{x_1^{\pm 1},\dots,x_r^{\pm 1}\}$, and set $O_X=(x_1,\dots,x_r)\in F(X)^r$. When a default ordered $r$-tuple of symbols is fixed we write $O_r$ for $O_X$, and in rank two we fix $X=(x,y)$ and $O_2=(x,y)$, occasionally writing $X_0=x^{-1},Y_0=y^{-1}$ or uppercase $X=x^{-1},Y=y^{-1}$ only where explicitly announced.

\begin{definition}\label{def:states-metrics}
A \emph{marked state} of rank $r\ge 1$ is a pair $(X;R)$ consisting of an ordered basis $X=(x_1,\dots,x_r)$ of distinct symbols from $\mathcal{V}$ and an ordered $r$-tuple $R=(R_1,\dots,R_r)\in F(X)^r$ of freely reduced words, called \emph{rows}. Its \emph{exponent matrix} $E_R\in M_r(\Z)$ has $(i,j)$-entry equal to the net exponent sum of $x_j$ in $R_i$.
\begin{enumerate}
\item On a fixed ordered basis $X$ of rank $r$, the \emph{elementary ordinary operations} on $R\in F(X)^r$ are:
\begin{itemize}
\item \emph{row inversion} (cost $0$), replacing $R_i$ by $R_i^{-1}$ for some $1\le i\le r$;
\item \emph{row conjugation} (cost $0$), replacing $R_i$ by the freely reduced form of $g R_i g^{-1}$ for some $1\le i\le r$ and $g\in F(X)$;
\item \emph{slide} or \emph{row multiplication} (cost $1$), replacing $R_i$ by the freely reduced form of $R_i R_j$ for distinct indices $1\le i,j\le r$ ($i\ne j$).
\end{itemize}
For states $R,U\in F(X)^r$, the \emph{ordinary slide distance} $d_{\AC}(R,U)\in\N\cup\{\infty\}$ is the minimum total cost of a finite sequence of elementary ordinary operations carrying $(X;R)$ to $(X;U)$ (with $\inf\varnothing=\infty$).
\item A \emph{stable path} is a finite sequence of operations combining elementary ordinary operations at the current active rank with two additional cost-$0$ operations:
\begin{itemize}
\item \emph{isolated stabilization (birth)}, which chooses a symbol $z\in\mathcal{V}$ absent from the active basis $X=(x_1,\dots,x_r)$, an insertion index $1\le \ell\le r+1$ in the basis, and a row slot $1\le k\le r+1$, replacing $X$ by $(x_1,\dots,x_{\ell-1},z,x_\ell,\dots,x_r)$ and $R$ by $(R_1,\dots,R_{k-1},z,R_k,\dots,R_r)$;
\item \emph{isolated destabilization (death)}, inverse to birth: whenever $r\ge 2$ and some active symbol $z=x_\ell$ satisfies $R_k=z$ for some row $k$ while neither $z$ nor $z^{-1}$ appears in any other freely reduced row $R_i$ ($i\ne k$), one deletes $x_\ell$ from $X$ and $R_k$ from $R$.
\end{itemize}
For marked states $(X;R)$ and $(X';U)$, the \emph{stable slide distance} $d_{\SAC}((X;R),(X';U))\in\N\cup\{\infty\}$ is the minimum number of slides along a stable path from $(X;R)$ to $(X';U)$; when $X'=X$ we abbreviate this to $d_{\SAC}(R,U)$.
\item Allowing in addition cost-$0$ \emph{row permutations} $(R_1,\dots,R_r)\mapsto(R_{\pi(1)},\dots,R_{\pi(r)})$ ($\pi\in S_r$) and cost-$0$ \emph{signed generator renamings} replacing $X=(x_1,\dots,x_r)$ by $X'=(x'_1,\dots,x'_r)$ and each $R_i$ by $\alpha(R_i)$ under the isomorphism $\alpha\colon F(X)\to F(X')$, $\alpha(x_j)=(x'_{\tau(j)})^{\eta_j}$ ($\tau\in S_r$, $\eta_j\in\{\pm 1\}$), defines the enlarged extended pseudometrics $d_{\AC}^\pm$ (without births or deaths) and $d_{\SAC}^\pm$ (with isolated births and deaths).
\end{enumerate}
\end{definition}

Because every zero-cost operation and every slide is invertible at the same cost ($R_i R_j\mapsto R_i$ via temporary inversion of row $j$, multiplication, and re-inversion), each $d\in\{d_{\AC},d_{\SAC},d_{\AC}^\pm,d_{\SAC}^\pm\}$ is symmetric and satisfies the triangle inequality, with $d_{\SAC}^\pm\le d_{\SAC}\le d_{\AC}$ and $d_{\SAC}^\pm\le d_{\AC}^\pm\le d_{\AC}$ on states sharing an ordered basis. Appending any conjugated signed donor $g R_j^\sigma g^{-1}$ ($\sigma\in\{\pm 1\}$, $j\ne i$) on the right of $R_i$ costs one slide: temporarily invert row $j$ if $\sigma=-1$, conjugate row $j$ by $g$, right-multiply row $i$ by row $j$, conjugate row $j$ by $g^{-1}$, and restore the sign of row $j$. Prepending $h=g R_j^\sigma g^{-1}$ on the left of $R_i$ likewise costs one slide because $h R_i=h(R_i h)h^{-1}$. Arbitrary free-basis automorphisms in $\Aut(F(X))$ and non-isolated Tietze substitutions are deliberately \emph{not} zero-cost operations in Definition~\ref{def:states-metrics}.

\begin{definition}\label{def:cyclic-counts}
Let $(X;R)$ be a marked state of rank $r\ge 1$.
\begin{enumerate}
\item For oriented letters $a\in\{x_\alpha,x_\alpha^{-1}\}$ and $b\in\{x_\beta,x_\beta^{-1}\}$ on \emph{distinct} generators ($\alpha\ne\beta$), and for any word $w\in F(X)$, let $c=c_1\cdots c_n$ ($n\ge 0$) be the cyclically reduced form of $w$. Define the \emph{linear count} $L_{ab}(u)$ of a freely reduced word $u=u_1\cdots u_k$ to be the number of indices $1\le s\le k-1$ with $u_s u_{s+1}=ab$ minus the number with $u_s u_{s+1}=b^{-1}a^{-1}$, and define the \emph{signed cyclic count} $q_{ab}(w)$ to be $0$ if $n\le 1$ and otherwise the number of cyclic indices $s\in\Z/n\Z$ with $c_s c_{s+1}=ab$ minus the number with $c_s c_{s+1}=b^{-1}a^{-1}$. Set
\begin{equation}\label{eq:Q-def}
Q(R)=\max\bigl(\{0\}\cup\bigl\{|q_{ab}(R_i)| : 1\le i\le r,\ a,b\text{ on distinct generators of }X\bigr\}\bigr).
\end{equation}
\item Let $(F_j)_{j\ge 0}$ be the Fibonacci sequence defined by $F_0=0$, $F_1=1$, and $F_{j+2}=F_{j+1}+F_j$ for $j\ge 0$. For integers $t\ge 0$, define the two-ended envelopes
\begin{equation}\label{eq:envelopes}
S_t=\sum_{s=1}^{t} F_{\min(s,t+1-s)},\qquad B_t=2S_t-\one_{\{t>0\}},
\end{equation}
with empty sum $S_0=B_0=0$, and for integers $N\ge 0$ set
\begin{equation}\label{eq:bN-circ}
b_N^\circ=\min\{t\ge 0 : S_t\ge N\}.
\end{equation}
\end{enumerate}
\end{definition}

Our first main theorem determines the exact even-budget maximum of $Q(R)$ on identity-exponent tuples across all four slide metrics.

\begin{theorem}\label{thm:cyclic-extremum}
For every rank $r\ge 2$, every integer $m\ge 1$, and every pseudometric $d\in\{d_{\AC},d_{\SAC},d_{\AC}^\pm,d_{\SAC}^\pm\}$ on marked states over a fixed ordered $r$-letter basis $X$,
\begin{equation}\label{eq:extremum-formula}
\max\bigl\{Q(R) : R\in F(X)^r,\ E_R=I_r,\ d(O_r,R)\le 2m\bigr\}=B_{2m}=4F_{m+2}-5.
\end{equation}
Moreover, there exists an explicit rank-two tuple $A_m\in F(x,y)^2$ (extended to rank $r>2$ by appending the $r-2$ untouched basis singletons $x_3,\dots,x_r$) such that $E_{A_m}=I_r$, $Q(A_m)=q_{xy}((A_m)_1)=4F_{m+2}-5$, and
\begin{equation}\label{eq:am-exact-dist}
d_{\AC}(O_r,A_m)=d_{\SAC}(O_r,A_m)=d_{\AC}^\pm(O_r,A_m)=d_{\SAC}^\pm(O_r,A_m)=2m.
\end{equation}
\end{theorem}

Our next two theorems treat the commutator-power family in $F(x,y)^2$:
\begin{equation}\label{eq:PN-def}
C=[x,y]=xyx^{-1}y^{-1},\qquad P_N=(x C^N,\, y)\qquad (N\in\N).
\end{equation}
Here $E_{P_N}=I_2$. For $N>0$, the cyclic turns of the first row consist of one $xx$ and $N$ copies of the four turns around $(x,y,x^{-1},y^{-1})$. Thus the signed counts for $xy,xy^{-1},x^{-1}y,x^{-1}y^{-1}$ are respectively $N,-N,-N,N$, with opposite counts on the inverse patterns. This also holds for $N=0$. Hence $Q(P_N)=N$, so Theorem~\ref{thm:cyclic-extremum} alone yields only a lower bound of order $2\log_\varphi N$ while the direct cycle-by-cycle path uses $2N$ slides. Separating $N=0$ from $N\ge 1$, and separating ordinary from stabilized paths, we establish the exact ordinary logarithmic rate and the stable logarithmic order of growth.

\begin{theorem}\label{thm:commutator-ordinary}
Let $\varphi=(1+\sqrt{5})/2$ and set
\begin{equation}\label{eq:K-const}
K_0=4\varphi^{7/2}\left(\frac{8}{e\log\varphi}\right)^2<1024.
\end{equation}
At $N=0$, $P_0=O_2$ satisfies $d_{\AC}(O_2,P_0)=d_{\AC}^\pm(O_2,P_0)=0$. For every integer $N\ge 1$, let $m\ge 2$ be the unique integer satisfying $F_m\le N<F_{m+1}$. Then
\begin{equation}\label{eq:ordinary-sandwich}
\begin{aligned}
\max\bigl\{b_N^\circ,\,4\log_\varphi(N/K_0)\bigr\}
&\le d_{\AC}^\pm(O_2,P_N) \\
&\le d_{\AC}(O_2,P_N)\le \min\bigl\{4m+2,\,2\lceil N/2\rceil\bigr\}.
\end{aligned}
\end{equation}
In particular, as $N\to\infty$ through positive integers,
\begin{equation}\label{eq:ordinary-asymp}
d_{\AC}(O_2,P_N)=4\log_\varphi N+O(1)\qquad\text{and}\qquad d_{\AC}^\pm(O_2,P_N)=4\log_\varphi N+O(1),
\end{equation}
with uniformly bounded additive error on $N\ge 1$.
\end{theorem}

\begin{theorem}\label{thm:commutator-stable}
At $N=0$, $d_{\SAC}(O_2,P_0)=d_{\SAC}^\pm(O_2,P_0)=0$. For every integer $N\ge 1$ and $m\ge 2$ with $F_m\le N<F_{m+1}$,
\begin{equation}\label{eq:stable-sandwich}
\begin{aligned}
\max\{2,b_N^\circ\}\le d_{\SAC}^\pm(O_2,P_N)&\le d_{\SAC}(O_2,P_N) \\
&\le d_{\AC}(O_2,P_N)\le \min\bigl\{4m+2,\,2\lceil N/2\rceil\bigr\},
\end{aligned}
\end{equation}
where $b_N^\circ=2\log_\varphi N+O(1)$. Consequently, allowing finite sequences of isolated stabilizations and destabilizations of arbitrary length and unbounded intermediate rank,
\begin{equation}\label{eq:stable-theta}
d_{\SAC}(O_2,P_N)=\Theta(\log N),\qquad d_{\SAC}^\pm(O_2,P_N)=\Theta(\log N)\quad (N\to\infty).
\end{equation}
\end{theorem}

\begin{remark}\label{rem:open-constants}
Theorems~\ref{thm:commutator-ordinary} and~\ref{thm:commutator-stable} determine the exact leading constant $4$ in base $\varphi$ for $d_{\AC}(O_2,P_N)$ and trap any base-$\varphi$ leading constant of $d_{\SAC}(O_2,P_N)$ within $[2,4]$, while pinning down exact small values such as $d_{\SAC}^\pm(O_2,P_N)=d_{\AC}(O_2,P_N)=2$ for $N\in\{1,2\}$, and $d_{\SAC}^\pm(O_2,P_N)=d_{\AC}(O_2,P_N)=4$ for $N\in\{3,4\}$ (Proposition~\ref{prop:small-exact}). In general, however, exact integer minima for $P_N$, the optimal additive constants in~\eqref{eq:ordinary-asymp}, and the sharp asymptotic constant (or existence of the limit $d_{\SAC}(O_2,P_N)/\log_\varphi N$) for stabilized paths remain open; Section~\ref{sec:open-problems} isolates the remaining questions.
\end{remark}

We also consider adaptive random paths for any one of the four distances $d$. On marked states from different bases put $d=\infty$ if no allowed path connects them. Take $\mathcal S$ to be the countable space of marked states or its quotient by $d=0$. A randomized legal path rule assigns to each input $R$ a probability distribution on \emph{finite} legal paths starting at $R$. Write $T_R$ for its number of slides and $K_R$ for its endpoint law on $\mathcal S$. One can project only the outputs and keep marked inputs. For inputs that are classes, specify a representative for each class or require a well-defined joint law of slide count and endpoint class, independent of representative. A path can be joined to another representative at zero cost. Write $K$ for the kernel, reserving $K_0$ for the numerical constant in~\eqref{eq:K-const}. For an input domain $\mathcal D$ with $|\mathcal D|\ge2$, define
\begin{equation}\label{eq:tv-dobrushin}
\begin{aligned}
\TV(p,q)&=\sup_{E\subseteq\mathcal{S}}|p(E)-q(E)|=\frac{1}{2}\sum_{z\in\mathcal{S}}|p(z)-q(z)|,\\
\eta_{\mathcal{D}}(K)&=\sup_{R,U\in\mathcal{D}}\TV(K_R,K_U).
\end{aligned}
\end{equation}

\begin{theorem}\label{thm:random-paths}
Fix $d\in\{d_{\AC},d_{\SAC},d_{\AC}^\pm,d_{\SAC}^\pm\}$ and a randomized legal path rule with almost surely finite slide counts $T_U$ and endpoint laws $K_U$.
\begin{enumerate}
\item For any input set $\mathcal{D}$ containing an anchor $O$ and inputs in the $d$-component of $O$ at arbitrarily large $d$-distance from $O$,
\begin{equation}\label{eq:asymp-dobrushin}
\lim_{c\to\infty}\sup_{R\in\mathcal{D}}\mathbb{P}(T_R>c)\ge 1-\eta_{\mathcal{D}}(K),
\end{equation}
and the constant $1-\eta$ is sharp for every $\eta\in[0,1]$. In particular, if $\{T_R : R\in\mathcal{D}\}$ is uniformly tight ($\lim_{c\to\infty}\sup_{R\in\mathcal{D}}\mathbb{P}(T_R>c)=0$), then $\eta_{\mathcal{D}}(K)=1$.
\item Let $\mathcal D$ be either of the two families with anchor specified below. Take anchor $O=O_2=(x,y)$, suppose $\sup_{R\in\mathcal{D}}\TV(K_{O_2},K_R)\le\eta<1$, and for any $\delta>0$ choose a single integer cutoff $c=c(K,O_2,\delta)\ge 0$ with $\mathbb{P}(T_{O_2}>c)\le\delta$. Then \emph{simultaneously for every $R\in\mathcal{D}$},
\begin{equation}\label{eq:uniform-family-tail}
\mathbb{P}\bigl(T_R\ge b(R)-c\bigr)\ge 1-\eta-\delta,
\end{equation}
where on $\mathcal{D}_A=\{O_2\}\cup\{A_m : m\ge 1\}$ one may take $b(O_2)=0$ and $b(A_m)=2m$ for any of the four metrics $d$, while on $\mathcal{D}_P=\{O_2\}\cup\{P_N : N\ge 1\}$ one may take $b(O_2)=0$ and $b(P_N)=\max\{2,b_N^\circ\}=2\log_\varphi N+O(1)$ for $d\in\{d_{\SAC},d_{\SAC}^\pm\}$, or $b(P_N)=\max\{2,b_N^\circ,\lceil 4\log_\varphi(N/K_0)\rceil\}=4\log_\varphi N+O(1)$ for $d\in\{d_{\AC},d_{\AC}^\pm\}$.
\end{enumerate}
\end{theorem}

\subsection{Context, prior work, and scope boundaries}\label{subsec:context}

Brooks introduced word counts~\cite{Brooks1981}. For their cyclic interpretation see Grigorchuk~\cite{Grigorchuk1995} as cited and proved in Fournier-Facio~\cite[Section~3.4.1, Lemma~3.37]{FournierFacio2020}. Two-letter patterns on distinct generators cannot overlap themselves. Talambutsa and Hartnick~\cite[Section~1]{HartnickTalambutsa2023} discuss algorithms for comparing counts. Calegari~\cite[Section~4.2.5, Lemma~4.74]{Calegari2009} writes punctured-torus rotation, normalized to vanish on the basis, as one quarter of the sum of the four homogeneous turn counts around $(x,y,x^{-1},y^{-1})$. Formula~\eqref{eq:rotation-def} uses the equivalent convention $q_{ba}=-q_{a^{-1}b^{-1}}$. We give proofs of the defect bounds because the constants and the signs on singletons matter here.

Fibonacci growth along row-multiplication chains appears in Bridson~\cite[Section~2, Lemma~2.7 and Proposition~2.8]{Bridson2015}, who tracks the two largest counters to bound relative normal area under stabilization and obtains much larger complexity lower bounds in higher rank, and in Riley~\cite[Section~2, Lemmas~2.2--2.3]{Riley2005}, who uses Fibonacci steps to navigate high elementary powers in $\SL_N(\Z)$. In our setting, arbitrary free conjugations prevent word-length bounds, and fixing identity exponent matrices at both endpoints forces every step's defect to be bounded simultaneously from the start and from the end of the path (yielding order $\varphi^{t/2}$ for $S_t$ rather than one-sided $\varphi^t$), while the rank-two ordinary lower bound of Theorem~\ref{thm:commutator-ordinary} strengthens the exponent further to $\varphi^{t/4}$ when the terminal rotation vector is $(\pm N,0)\tr$.

Several related questions use different endpoints or prices. An auxiliary generator kept throughout a path gives one way of obtaining stable upper bounds. Our lower bound must cover paths that also delete original generators. Tests in nilpotent quotients can miss these distances. For instance, modulo the third lower central subgroup, $C$ is central and $xC^N=y^{-N}xy^N$, so $P_N$ is then free to reach. Computing a power by an addition chain also differs from returning the second row to $y$ with the first equal to $xC^N$.

For isolated insertion and deletion see Lackenby~\cite[Section~1, move~(4)]{Lackenby2026}. His supplementary move~(4+) in Section~2.1 still requires absence from the remaining relators on deletion. Section~\ref{sec:open-problems} discusses some changes of the rules. All examples $A_m$ and $P_N$ are ordinarily reachable. These results leave the general ordinary and stable Andrews--Curtis questions open.

\section{Methodology}\label{sec:methods}

Fereydoun Memarzanjany directed the broader research project. The mathematical development, checks and writing described below used AI tools.

\emph{Research and earlier reviews.} An OpenAI Astra note introduced $P_N$ in this project, its $2N$-slide path, a coarse cyclic defect estimate and the endpoint-law obstruction. OpenAI GPT-6.3 Astra developed the defect and singleton lemmas, the lifetime argument, the extremal construction, the probability estimates and prototype code. A subsequent Astra review proposed the rotation bound, the affine lifts with Fibonacci digits, the two-slide increment and the rank-two block lower bound. The linear transport in Lemma~\ref{lem:commutator-lifts} adapts an argument from F.~Memarzanjany's unpublished project manuscript \emph{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests} (2 January 2027, proof of Lemma~6.2, p.~24), developed with GPT-6.3 Astra for a different family. Another Astra review checked the extensions and specified the group conjugations and the midpoint sum.

\emph{Drafting and revision.} Google Gemini~4 Carbon (high reasoning effort) wrote the combined manuscript, researched references, expanded the proofs, including the singleton remainder, signed symmetries and one-edge blocks, and wrote the finite test program. OpenAI GPT-6.3 Astra (maximum reasoning effort) independently reviewed that draft, checked sources, corrected the cut notation and the hypothesis on iterated kernels, supplied the coefficient parity argument in Section~\ref{sec:open-problems}, revised the exposition and repaired and reran the tests.

\emph{Evidence and availability.} Sections~\ref{sec:quasimorphisms}--\ref{sec:random-paths} give mathematical proofs. Section~\ref{sec:checks} describes ancillary checks with Python~3.12.3. The script and outputs are retained in the private review materials. The enumerations are generated from the definitions, and the example words are given explicitly. No external data set is needed to establish the results. We claim no Lean verification of this paper. Related formal work on finite Dobrushin coefficients and testing inequalities concerns background material only.

\section{Two-letter cyclic counts and the punctured-torus rotation}\label{sec:quasimorphisms}

Throughout this section let $F=F(X)$ be a free group on an ordered finite alphabet $X$. For any freely reduced word $u=u_1\cdots u_k\in F$ ($k\ge 1$), write $\mathrm{first}(u)=u_1$ and $\mathrm{last}(u)=u_k$.

\subsection{Two-letter Brooks counts and the singleton sign constraint}\label{subsec:two-letter}

Fix oriented letters $a,b$ lying on \emph{distinct} generators of $X$, so that $a\notin\{b,b^{-1}\}$. Recall from Definition~\ref{def:cyclic-counts} the linear count $L_{ab}$ and signed cyclic count $q_{ab}$; when $a,b$ are fixed we abbreviate $L=L_{ab}$ and $q=q_{ab}$. Define the directed turn weight $\tau=\tau_{ab}\colon (X\cup X^{-1})^2\to\{-1,0,1\}$ by
\begin{equation}\label{eq:turn-weight}
\tau(c,d)=\begin{cases}
+1,&\text{if }c=a\text{ and }d=b,\\
-1,&\text{if }c=b^{-1}\text{ and }d=a^{-1},\\
0,&\text{otherwise.}
\end{cases}
\end{equation}
Notice that $\tau(d^{-1},c^{-1})=-\tau(c,d)$, $\tau(c,c)=0$ (because $a\ne b$), and $\tau(c,c^{-1})=0$ (because $a\ne b^{-1}$). For any freely reduced word $u=u_1\cdots u_k$, $L(u)=\sum_{s=1}^{k-1}\tau(u_s,u_{s+1})$, while if $c=c_1\cdots c_n$ is cyclically reduced, $q(c)=0$ for $n\le 1$ and $q(c)=L(c)+\tau(c_n,c_1)$ for $n\ge 2$ (which also holds at $n=1$ because $c_1=c_1$ gives $\tau(c_1,c_1)=0$).

\begin{lemma}\label{lem:q-defect}
Let $a,b$ be oriented letters on distinct generators of $X$, and put $L=L_{ab}$ and $q=q_{ab}$. For all $w,u,v\in F(X)$, the function $q$ is conjugacy invariant, satisfies $q(w^{-1})=-q(w)$ and $q(w^n)=n\,q(w)$ for all $n\in\Z$, and obeys
\begin{equation}\label{eq:q-defects}
|L(w)-q(w)|\le 1,\qquad |q(uv)-q(u)-q(v)|\le 2.
\end{equation}
Both inequalities in~\eqref{eq:q-defects} are sharp whenever $|X|\ge 2$.
\end{lemma}

\begin{proof}
We first show that $|L(uv)-L(u)-L(v)|\le 1$ for all freely reduced words $u,v\in F(X)$. Write $u=u_0 s$ and $v=s^{-1} v_0$ as freely reduced concatenations with maximal middle cancellation, so that $uv$ has freely reduced form $u_0 v_0$. Because $\tau(d^{-1},c^{-1})=-\tau(c,d)$, we have $L(s^{-1})=-L(s)$, so the internal turns of $s$ and $s^{-1}$ cancel in $L(u)+L(v)$. If $u_0$ or $v_0$ is empty, at most one boundary join of $s$ or $s^{-1}$ was present and no new join appears in $u_0 v_0$, giving $|L(uv)-L(u)-L(v)|\le 1$. If $s$ is empty while $u_0,v_0$ are nonempty, $L(uv)-L(u)-L(v)=\tau(\mathrm{last}(u_0),\mathrm{first}(v_0))\in\{-1,0,1\}$. When $u_0,s,v_0$ are all nonempty, put $p=\mathrm{last}(u_0)^{-1}$, $h=\mathrm{first}(s)$, and $k=\mathrm{first}(v_0)$. Free reducedness of $u_0 s$, $s^{-1}v_0$, and $u_0 v_0$ means precisely that $p,h,k$ are three pairwise distinct oriented letters. Introduce the antisymmetric function $f(c,d)=\tau(c^{-1},d)$, which equals $+1$ on $(a^{-1},b)$, $-1$ on $(b,a^{-1})$, and $0$ on every other ordered pair. Then
\[
\begin{aligned}
L(uv)-L(u)-L(v)&=\tau(p^{-1},k)-\tau(p^{-1},h)-\tau(h^{-1},k)\\
&=f(p,k)-f(p,h)-f(h,k).
\end{aligned}
\]
Because $f$ is supported exclusively on the two opposite pairs $(a^{-1},b)$ and $(b,a^{-1})$ between the two letters $a^{-1}$ and $b$, at most one of the three pairs $(p,k),(p,h),(h,k)$ among the three distinct elements $\{p,h,k\}$ can equal $\{a^{-1},b\}$ as an unordered set. Hence at most one of $f(p,k),f(p,h),f(h,k)$ is nonzero, proving $|L(uv)-L(u)-L(v)|\le 1$. In particular, $L(w^{-1})=-L(w)$ implies $|L(g w g^{-1})-L(w)|\le 2$ for all $g,w\in F(X)$.

Now write $w=t c t^{-1}$ in freely reduced form with $c$ cyclically reduced. If $c=1$ then $w=1$, $L(w)=q(w)=0$, and $L(w^n)=0$ for all $n\ge 1$. If $c\ne 1$, then $w^n=t c^n t^{-1}$ is freely reduced for every integer $n\ge 1$, and
\[
\begin{aligned}
L(c^n)&=n\,L(c)+(n-1)\tau(\mathrm{last}(c),\mathrm{first}(c))\\
&=n\,q(c)-\tau(\mathrm{last}(c),\mathrm{first}(c)).
\end{aligned}
\]
Since $|L(t c^n t^{-1})-L(c^n)|\le 2$, dividing by $n$ and letting $n\to\infty$ gives $\lim_{n\to\infty} L(w^n)/n=q(c)=q(w)$. Because $|L(g w^n g^{-1})-L(w^n)|\le 2$ for every $g\in F(X)$, dividing by $n\to\infty$ shows $q(g w g^{-1})=q(w)$; similarly $L(w^{-n})=-L(w^n)$ gives $q(w^{-1})=-q(w)$, and $L((w^m)^n)=L(w^{mn})$ gives $q(w^m)=m\,q(w)$ for $m\ge 0$, hence for all $m\in\Z$ by oddness. Applying the linear defect bound inductively gives $|L(w^n)-n L(w)|\le n-1$ for $n\ge 1$; dividing by $n$ and letting $n\to\infty$ yields $|q(w)-L(w)|\le 1$.

For the product bound, expand $(uv)^n$ for $n\ge 1$ as the telescoping product of $n+1$ factors
\begin{equation}\label{eq:uv-telescope}
(uv)^n=u^n\cdot (u^{1-n} v u^{n-1})\cdots (u^{-1} v u)\cdot v.
\end{equation}
By $n$ applications of the linear defect bound, $L((uv)^n)$ differs from $L(u^n)+\sum_{j=0}^{n-1} L(u^{-j} v u^j)$ by at most $n$. By $|L-q|\le 1$ and conjugacy invariance of $q$, each summand $L(u^{-j} v u^j)$ differs from $q(u^{-j} v u^j)=q(v)$ by at most $1$ ($n$ terms, contributing error at most $n$), while $|L(u^n)-n q(u)|=|L(u^n)-q(u^n)|\le 1$. Thus $|L((uv)^n)-n(q(u)+q(v))|\le 2n+1$. Dividing by $n$ and letting $n\to\infty$ proves $|q(uv)-q(u)-q(v)|\le 2$.

For sharpness when $a=x$ and $b=y$ on distinct basis letters $x,y\in X$: taking $w=yx$ gives $L_{xy}(yx)=0$ and $q_{xy}(yx)=1$ (from the closing turn $xy$), while taking $u=x$ and $v=y x^{-1} y^{-2}$ gives $q_{xy}(u)=0$, $q_{xy}(v)=q_{xy}(x^{-1} y^{-1})=-1$ (from the closing turn $y^{-1}x^{-1}$), and $q_{xy}(uv)=q_{xy}(x y x^{-1} y^{-2})=+1$ (the five cyclic turns of $x y x^{-1} y^{-2}$ are $xy$, $yx^{-1}$, $x^{-1}y^{-1}$, $y^{-1}y^{-1}$, and $y^{-1}x$, of weights $+1,0,0,0,0$), whence $q_{xy}(uv)-q_{xy}(u)-q_{xy}(v)=1-0-(-1)=+2$.
\end{proof}

The constant term $-5$ in Theorem~\ref{thm:cyclic-extremum} hinges on which oriented singletons can produce the extreme defect $\pm 2$.

\begin{lemma}\label{lem:singleton-sign}
Let $a,b$ be oriented letters on distinct generators of $X$ and put $q=q_{ab}$. Suppose $u,v\in F(X)$ and at least one of $u$ or $v$ is conjugate in $F(X)$ to a single oriented letter $z\in X\cup X^{-1}$.
\begin{enumerate}
\item If $q(uv)-q(u)-q(v)=+2$, then $z\in\{a,b\}$.
\item If $q(uv)-q(u)-q(v)=-2$, then $z\in\{a^{-1},b^{-1}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $uv$ and $vu=v(uv)v^{-1}$ are conjugate, $q(uv)-q(u)-q(v)$ is symmetric in $u$ and $v$, so we may assume $u=h z h^{-1}$ for some $h\in F(X)$. Replacing $(u,v)$ by $(z,h^{-1}v h)$ preserves $q(u)=0$, $q(v)$, and $q(uv)=q(h(z\cdot h^{-1}v h)h^{-1})$. Now write the freely reduced form of $h^{-1}v h$ as $z^\alpha w z^\beta$ with $\alpha,\beta\in\Z$, where $w$ is freely reduced and either $w=1$ or neither $\mathrm{first}(w)$ nor $\mathrm{last}(w)$ lies in $\{z,z^{-1}\}$. Conjugating both $z$ and $z^\alpha w z^\beta$ by $z^\beta$ leaves $z$ fixed and carries $z^\alpha w z^\beta$ to $z^k w$ with $k=\alpha+\beta\in\Z$, while $z^\beta(z\cdot z^\alpha w z^\beta)z^{-\beta}=z^{k+1}w$. Thus
\[
q(uv)-q(u)-q(v)=q(z^{k+1}w)-q(z^k w).
\]
If $w=1$, then $q(z^n)=0$ for every $n\in\Z$ and the difference vanishes. Assume henceforth that $w\ne 1$, and put $c_1=\mathrm{first}(w)\notin\{z,z^{-1}\}$ and $c_m=\mathrm{last}(w)\notin\{z,z^{-1}\}$ (here $w$ need not be cyclically reduced, for instance if $c_m=c_1^{-1}$). For every nonzero integer $n\in\Z\setminus\{0\}$, put $\eta=\sign(n)\in\{\pm 1\}$; because $c_1\ne z^{-\eta}$ and $c_m\ne z^{-\eta}$, the concatenation $z^n w$ is \emph{both} freely reduced and cyclically reduced. Its $(|n|-1)$ adjacent $(z^\eta,z^\eta)$ turns have $\tau$-weight $0$, so
\begin{equation}\label{eq:znw-exact}
q(z^n w)=L(w)+\tau(z^\eta,c_1)+\tau(c_m,z^\eta)\qquad (n\in\Z\setminus\{0\}).
\end{equation}
If $k\ge 1$ or $k\le -2$, then $\sign(k+1)=\sign(k)$, so~\eqref{eq:znw-exact} gives $q(z^{k+1}w)-q(z^k w)=0$. Only $k=0$ and $k=-1$ remain:
\begin{itemize}
\item When $k=0$,~\eqref{eq:znw-exact} at $n=1$ gives
\[
q(zw)-q(w)=\bigl(L(w)-q(w)\bigr)+\tau(z,c_1)+\tau(c_m,z).
\]
Since $|L(w)-q(w)|\le 1$ by Lemma~\ref{lem:q-defect}, attaining $q(zw)-q(w)=+2$ forces $\tau(z,c_1)=+1$ or $\tau(c_m,z)=+1$. By~\eqref{eq:turn-weight}, $\tau(z,c_1)=+1$ implies $z=a$, while $\tau(c_m,z)=+1$ implies $z=b$; hence $z\in\{a,b\}$.
\item When $k=-1$,~\eqref{eq:znw-exact} at $n=-1$ gives
\[
q(w)-q(z^{-1}w)=\bigl(q(w)-L(w)\bigr)-\tau(z^{-1},c_1)-\tau(c_m,z^{-1}).
\]
Since $|q(w)-L(w)|\le 1$, attaining $+2$ forces $\tau(z^{-1},c_1)=-1$ or $\tau(c_m,z^{-1})=-1$. By~\eqref{eq:turn-weight}, $\tau(z^{-1},c_1)=-1$ implies $z^{-1}=b^{-1}$ (so $z=b$), while $\tau(c_m,z^{-1})=-1$ implies $z^{-1}=a^{-1}$ (so $z=a$); again $z\in\{a,b\}$.
\end{itemize}
This proves~(1). For~(2), if $q(uv)-q(u)-q(v)=-2$, oddness of $q$ gives $q(v^{-1}u^{-1})-q(v^{-1})-q(u^{-1})=+2$, where $u^{-1}$ or $v^{-1}$ is conjugate to $z^{-1}$; applying~(1) yields $z^{-1}\in\{a,b\}$, that is, $z\in\{a^{-1},b^{-1}\}$.
\end{proof}

\subsection{The punctured-torus rotation quasimorphism}\label{subsec:rotation}

Specialize now to rank two with ordered basis $(x,y)$. Following Calegari~\cite[Section~4.2.5, Lemma~4.74]{Calegari2009}, define $r\colon F(x,y)\to\frac{1}{4}\Z\subset\R$ by
\begin{equation}\label{eq:rotation-def}
r(w)=\frac{q_{xy}(w)-q_{x y^{-1}}(w)-q_{x^{-1}y}(w)+q_{x^{-1}y^{-1}}(w)}{4}.
\end{equation}
Place the four oriented letters in the circular order $(x,y,x^{-1},y^{-1})$ (indexed modulo $4$), and define the quarter-turn weight $\omega(c,d)$ on $(c,d)\in\{x,y,x^{-1},y^{-1}\}^2$ to be $+1/4$ if $d$ immediately follows $c$ in this circular order (the four pairs $(x,y)$, $(y,x^{-1})$, $(x^{-1},y^{-1})$, $(y^{-1},x)$), $-1/4$ if $d$ immediately precedes $c$ (their four reverses $(y,x)$, $(x^{-1},y)$, $(y^{-1},x^{-1})$, $(x,y^{-1})$), and $0$ if $d\in\{c,c^{-1}\}$. Summing the four definitions~\eqref{eq:turn-weight} shows that
\begin{equation}\label{eq:omega-sum}
\omega(c,d)=\frac{\tau_{xy}(c,d)-\tau_{x y^{-1}}(c,d)-\tau_{x^{-1}y}(c,d)+\tau_{x^{-1}y^{-1}}(c,d)}{4}.
\end{equation}
Consequently, setting $L_r(u)=\sum_{s=1}^{k-1}\omega(u_s,u_{s+1})$ on a freely reduced word $u=u_1\cdots u_k$, we have $r(w)=0$ when the cyclic reduction $c=c_1\cdots c_n$ of $w$ has length $n\le 1$, and $r(w)=L_r(c)+\omega(c_n,c_1)$ when $n\ge 2$.

\begin{lemma}\label{lem:rotation-defect}
On $F(x,y)$, the function $r$ in~\eqref{eq:rotation-def} is a homogeneous quasimorphism (in particular conjugacy invariant and odd under inversion) satisfying
\begin{equation}\label{eq:r-defects}
|L_r(uv)-L_r(u)-L_r(v)|\le\frac{1}{2},\quad |L_r(w)-r(w)|\le\frac{1}{2},\quad |r(uv)-r(u)-r(v)|\le 1
\end{equation}
for all $w,u,v\in F(x,y)$. Furthermore, for $C=[x,y]=xyx^{-1}y^{-1}$ one has $r(y)=0$, $r(C^n)=n$ for every $n\in\Z$, and $r(x C^N)=N$ for every integer $N\ge 0$; and for every signed generator automorphism $\alpha\in\Aut(F(x,y))$ sending $(x,y)$ to a signed permutation of $(x,y)$ one has $r(\alpha(w))=\det(E_\alpha)\,r(w)$ for all $w\in F(x,y)$.
\end{lemma}

\begin{proof}
Homogeneity $r(w^n)=n\,r(w)$ ($n\in\Z$), conjugacy invariance, and oddness follow immediately from~\eqref{eq:rotation-def} and Lemma~\ref{lem:q-defect}. To bound the linear defect of $L_r$, write freely reduced $u=u_0 s$ and $v=s^{-1}v_0$ with maximal cancellation. Since $\omega(d^{-1},c^{-1})=-\omega(c,d)$, the internal $\omega$-sums of $s$ and $s^{-1}$ cancel. If any of $u_0,s,v_0$ is empty, at most two $\omega$-turns of magnitude $\le 1/4$ each appear in $L_r(uv)-L_r(u)-L_r(v)$ (in fact at most one), giving magnitude $\le 1/2$. When $u_0,s,v_0$ are all nonempty, set $p=\mathrm{last}(u_0)^{-1}$, $h=\mathrm{first}(s)$, and $k=\mathrm{first}(v_0)$ as in Lemma~\ref{lem:q-defect}, and put $g(c,d)=\omega(c^{-1},d)$. Observe that $c^{-1}$ is the antipodal point to $c$ on the four-letter circle $(x,y,x^{-1},y^{-1})$, so $g(c,d)=0$ whenever $d\in\{c,c^{-1}\}$, and $|g(c,d)|=1/4$ otherwise. Because $p,h,k$ are three distinct elements of the four-element set $\{x,y,x^{-1},y^{-1}\}$, the pigeonhole principle forces \emph{one} of the three pairs $\{p,k\},\{p,h\},\{h,k\}$ to be an antipodal pair $\{z,z^{-1}\}$, on which $g$ vanishes. The remaining two terms in $g(p,k)-g(p,h)-g(h,k)$ each have absolute value at most $1/4$, proving $|L_r(uv)-L_r(u)-L_r(v)|\le 1/2$.

By induction, $|L_r(w^n)-n L_r(w)|\le (n-1)/2$ for $n\ge 1$; dividing by $n$ and using $\lim_{n\to\infty}L_r(w^n)/n=r(w)$ yields $|r(w)-L_r(w)|\le 1/2$. Expanding $(uv)^n$ as in~\eqref{eq:uv-telescope}, the $n$ product joins contribute at most $n/2$ to $L_r((uv)^n)$, replacing each $L_r(u^{-j}v u^j)$ by $r(u^{-j}v u^j)=r(v)$ contributes at most $n/2$, and $|L_r(u^n)-n r(u)|\le 1/2$; dividing by $n\to\infty$ proves $|r(uv)-r(u)-r(v)|\le 1$.

For $C=xyx^{-1}y^{-1}$, the four cyclic turns $(x,y),(y,x^{-1}),(x^{-1},y^{-1}),(y^{-1},x)$ each have $\omega$-weight $+1/4$, so $r(C)=1$ and $r(C^n)=n$ for all $n\in\Z$ by homogeneity, while singletons have $r(x)=r(y)=0$. For every integer $N\ge 1$, the word $x C^N=x(xyx^{-1}y^{-1})^N$ is freely and cyclically reduced of length $4N+1$: its initial turn $(x,x)$ has $\omega(x,x)=0$, and the remaining $4N$ cyclic turns (including the closing turn $(y^{-1},x)$) traverse the positive four-cycle $(x,y),(y,x^{-1}),(x^{-1},y^{-1}),(y^{-1},x)$ exactly $N$ times, giving $r(x C^N)=N$ (whereas for negative exponents $x C^{-1}=(xy)x(xy)^{-1}$ is conjugate to $x$ and has $r(x C^{-1})=0$).

Finally, the eight signed generator automorphisms $\alpha$ of $F(x,y)$ are generated by $x\mapsto x^{-1}$ (determinant $-1$, carrying $(x,y,x^{-1},y^{-1})$ to the reversed cyclic order $(x^{-1},y,x,y^{-1})$), $y\mapsto y^{-1}$ (determinant $-1$, carrying it to $(x,y^{-1},x^{-1},y)$), and $x\leftrightarrow y$ (determinant $-1$, carrying it to $(y,x,y^{-1},x^{-1})$). Each generator reverses the circular orientation of $(x,y,x^{-1},y^{-1})$ and hence negates $\omega$ and $r$, proving $r(\alpha(w))=\det(E_\alpha)\,r(w)$ for all $w\in F(x,y)$.
\end{proof}

\section{Isolated generator lifetimes, two-ended envelopes, and the rank-two extremum}\label{sec:extremum}

We now establish the two-ended Fibonacci estimates under arbitrary isolated stabilizations and destabilizations and construct the extremal family $A_m$ proving Theorem~\ref{thm:cyclic-extremum}.

\subsection{Isolated-lifetime enlargement and two-ended Fibonacci bounds}\label{subsec:lifetime-bound}

Recall the sequences $S_t=\sum_{s=1}^t F_{\min(s,t+1-s)}$ and $B_t=2S_t-\one_{\{t>0\}}$ from~\eqref{eq:envelopes}.

\begin{lemma}\label{lem:envelope-identities}
\begin{enumerate}
\item For every integer $m\ge 0$, using $\sum_{j=1}^m F_j=F_{m+2}-1$, one has
\begin{equation}\label{eq:St-closed}
S_{2m}=2(F_{m+2}-1),\qquad S_{2m+1}=S_{2m}+F_{m+1}=F_{m+4}-2,
\end{equation}
and for $m\ge 1$, $B_{2m}=4F_{m+2}-5$ and $B_{2m-1}=2F_{m+3}-5$. Both $(S_t)_{t\ge 0}$ and $(B_t)_{t\ge 0}$ are strictly increasing.
\item Let $L\ge 2$ and let $e_1,\dots,e_L$ be the standard column basis of $\Z^L$. If a row vector $w^{(0)}=\pm e_h\tr$ is updated $k\ge 0$ times by elementary column operations $w^{(d)}=w^{(d-1)}(I_L+\eta_d e_{p_d} e_{q_d}\tr)$ with $p_d\ne q_d$ and $\eta_d\in\{\pm 1\}$, then the largest and second-largest absolute coordinates of $w^{(k)}$ are at most $F_{k+1}$ and $F_k$, respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
In~(1), splitting $s=1,\dots,2m$ into $1\le s\le m$ and $m+1\le s\le 2m$ gives $S_{2m}=2\sum_{s=1}^m F_s=2(F_{m+2}-1)$, and adding the middle term $F_{m+1}$ gives $S_{2m+1}=2F_{m+2}+F_{m+1}-2=F_{m+2}+(F_{m+2}+F_{m+1})-2=F_{m+4}-2$. Thus $B_{2m}=4(F_{m+2}-1)-1=4F_{m+2}-5$ for $m\ge 1$, and $B_{2m-1}=2(F_{m+3}-2)-1=2F_{m+3}-5$ (including $m=1$, where $2F_4-5=1=2S_1-1$). Since $S_{2m+1}-S_{2m}=F_{m+1}\ge 1$ for $m\ge 0$ and $S_{2m+2}-S_{2m+1}=2F_{m+3}-F_{m+4}=F_{m+3}-F_{m+2}=F_{m+1}\ge 1$ for $m\ge 0$, $(S_t)_{t\ge 0}$ is strictly increasing; as $B_0=0<1=B_1$ and $B_{t+1}-B_t=2(S_{t+1}-S_t)\ge 2$ for $t\ge 1$, $(B_t)_{t\ge 0}$ is also strictly increasing.

In~(2), at $k=0$ the absolute coordinates of $\pm e_h\tr$ in nonincreasing order are $(1,0,0,\dots)=(F_1,F_0,0,\dots)$. Suppose at step $d-1$ the two largest absolute coordinates of $w^{(d-1)}$ are $M_1\le F_d$ and $M_2\le F_{d-1}$. Because $p_d\ne q_d$, the update $w^{(d)}=w^{(d-1)}+\eta_d(w^{(d-1)}e_{p_d})e_{q_d}\tr$ modifies only coordinate $q_d$, replacing $w^{(d-1)}_{q_d}$ by $w^{(d-1)}_{q_d}+\eta_d w^{(d-1)}_{p_d}$ of absolute value at most $|w^{(d-1)}_{q_d}|+|w^{(d-1)}_{p_d}|\le M_1+M_2\le F_d+F_{d-1}=F_{d+1}$, while every other coordinate (each at most $M_1\le F_d$) is unchanged. Hence the two largest absolute coordinates of $w^{(d)}$ are at most $F_{d+1}$ and $F_d$.
\end{proof}

\begin{proposition}\label{prop:two-ended-q}
Let $(X;R)$ and $(X';U)$ be marked states of the same rank $r\ge 2$ with $E_R=I_r$ and $E_U=I_r$. Suppose a path under $d_{\SAC}^\pm$ (allowing arbitrary finite sequences of row inversions, row conjugations, row permutations, signed generator renamings, and isolated births and deaths) carries $(X;R)$ to $(X';U)$ using $t\ge 0$ slides.
\begin{enumerate}
\item One has $|Q(U)-Q(R)|\le 2S_t$, and $t\ne 1$ (no single-slide path under $d_{\SAC}^\pm$ joins two rank-$r$ states with $E_R=E_U=I_r$).
\item If $R=O_X$ is the ordered basis tuple, then $Q(U)\le B_t=2S_t-\one_{\{t>0\}}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose the path performs $b\ge 0$ isolated births and $t\ge 0$ slides; since $(X;R)$ and $(X';U)$ both have rank $r$, the path also performs $b$ isolated deaths. Introduce $L=r+b$ distinct formal \emph{lifetime} generator symbols $\xi_1,\dots,\xi_L$ and work in the single ambient free group $\widehat{F}=F(\xi_1,\dots,\xi_L)$, reserving $L$ persistent row slots $1,\dots,L$.

Write $\widetilde R_\ell^{\mathrm{init}}$ for the stored words before any operations. Initially, identify the $r$ symbols of $X=(x_1,\dots,x_r)$ with $(\xi_1,\dots,\xi_r)$, load the lifted words of $R_1,\dots,R_r$ into persistent slots $1,\dots,r$, load the idle positive singletons $\xi_{r+1},\dots,\xi_L$ into persistent slots $r+1,\dots,L$, mark generator lifetimes $\{1,\dots,r\}$ and row slots $\{1,\dots,r\}$ as active with row-orientation signs $\tau_1=\dots=\tau_L=+1$, and mark $\{r+1,\dots,L\}$ as dormant. Follow the path step by step while maintaining:
\begin{itemize}
\item a bijection from the current active printed generators to a signed $r_{\mathrm{act}}$-element subset of $\{\xi_1^{\pm 1},\dots,\xi_L^{\pm 1}\}$ (updated at signed generator renamings by precomposing with the inverse signed renaming, at the $m$-th birth by assigning the fresh lifetime $+\xi_{r+m}$ to the newly inserted symbol even if its printed name reuses a previously deleted symbol, and at an isolated death by retiring that lifetime symbol);
\item a bijection from the current active printed row positions to an $r_{\mathrm{act}}$-element subset of persistent slots $\{1,\dots,L\}$, together with stored words $\widetilde{R}_1,\dots,\widetilde{R}_L\in\widehat{F}$ and signs $\tau_1,\dots,\tau_L\in\{\pm 1\}$ such that each active printed row corresponds under the active generator identification to $\widetilde{R}_i^{\tau_i}$:
\begin{itemize}
\item row permutations permute the active slot pointers without altering $(\widetilde{R}_i,\tau_i)$;
\item the $m$-th birth activates slot $r+m$ (which holds $\widetilde{R}_{r+m}=\xi_{r+m}$, $\tau_{r+m}=+1$);
\item an isolated death of active printed symbol $z$ (identified with $\xi_\lambda^\eta$, $\eta\in\{\pm 1\}$) at active row slot $k$ occurs only when $\widetilde{R}_k^{\tau_k}=\xi_\lambda^\eta$ and $\xi_\lambda^{\pm 1}$ occurs in \emph{no} other active word; we deactivate slot $k$, leaving $\widetilde{R}_k=\xi_\lambda^{\pm 1}$ parked unchanged thereafter, and because $\xi_\lambda$ is never assigned to any future birth, $\xi_\lambda^{\pm 1}$ never appears in any active word at any subsequent time;
\item inverting active slot $i$ flips $\tau_i\leftarrow -\tau_i$ and leaves $\widetilde{R}_i$ unchanged;
\item conjugating active slot $i$ by an active word $g$ (lifting to $\tilde{g}\in\widehat{F}$) replaces $\widetilde{R}_i$ by $\tilde{g}\widetilde{R}_i\tilde{g}^{-1}$, since $\tilde{g}\widetilde{R}_i^{\tau_i}\tilde{g}^{-1}=(\tilde{g}\widetilde{R}_i\tilde{g}^{-1})^{\tau_i}$;
\item at the $s$-th slide ($1\le s\le t$), where active slot $i_s$ is multiplied on the right by active slot $j_s\ne i_s$, put $\sigma_s=\tau_{i_s}\tau_{j_s}\in\{\pm 1\}$; when $\tau_{i_s}=+1$ we update $\widetilde{R}_{i_s}\leftarrow \widetilde{R}_{i_s}\widetilde{R}_{j_s}^{\sigma_s}$, and when $\tau_{i_s}=-1$ we have $\widetilde{R}_{i_s}^{-1}\widetilde{R}_{j_s}^{\tau_{j_s}}=(\widetilde{R}_{j_s}^{-\tau_{j_s}}\widetilde{R}_{i_s})^{-1}=(\widetilde{R}_{j_s}^{\sigma_s}\widetilde{R}_{i_s})^{-1}$, so we keep $\tau_{i_s}=-1$ and update $\widetilde{R}_{i_s}\leftarrow \widetilde{R}_{j_s}^{\sigma_s}\widetilde{R}_{i_s}$.
\end{itemize}
\end{itemize}

Let $\widetilde{E}_s\in M_L(\Z)$ be the $L\times L$ exponent matrix of $(\widetilde{R}_1,\dots,\widetilde{R}_L)$ in $\widehat{F}$ after $s$ slides ($0\le s\le t$). Because $E_R=I_r$ and slots $r+1,\dots,L$ initially hold $\xi_{r+1},\dots,\xi_L$, we have $\widetilde{E}_0=I_L$. Each slide $s$ multiplies the exponent matrix on the left by the elementary transvection
\begin{equation}\label{eq:Ms-transvection}
M_s=I_L+\sigma_s e_{i_s}e_{j_s}\tr\qquad (i_s\ne j_s,\ \sigma_s\in\{\pm 1\}),
\end{equation}
while zero-cost steps leave $\widetilde{E}$ unchanged. At the end of the path ($s=t$), the $r$ surviving active slots contain words purely in the $r$ surviving active lifetimes and represent $U$ (up to row permutations, row signs $\tau_i$, and signed lifetime identifications), so $E_U=I_r$ implies that their $r$ rows in $\widetilde{E}_t$ are the $r$ signed unit vectors in the surviving lifetime columns; meanwhile, the $b=L-r$ retired slots hold singletons $\xi_\lambda^{\pm 1}$ for the $b$ distinct retired lifetimes, furnishing the remaining $b$ signed unit vectors. Hence
\begin{equation}\label{eq:W-signed-perm}
W:=\widetilde{E}_t=M_t M_{t-1}\cdots M_1
\end{equation}
is an $L\times L$ signed permutation matrix. Immediately $t\ne 1$: for $t=1$, row $i_1$ of $M_1=I_L+\sigma_1 e_{i_1}e_{j_1}\tr$ has two nonzero entries ($1$ and $\sigma_1$), which is never a signed unit vector.

For precision, take the stored words at index $s<t$ just before slide $s+1$, after all intervening free moves, and at index $t$ after the final free moves. Their exponent vectors and individual conjugacy-invariant values equal those immediately after slide $s$ (initial values for $s=0$). The product defect must use the actual representatives just before multiplication.

Now choose any active terminal row $U_{i_*}$ and any oriented letters $a,b$ on distinct generators of $X'$; under the terminal lifetime identification, $a$ and $b$ correspond to oriented letters $\tilde{a}\in\{\xi_\alpha^{\pm 1}\}$ and $\tilde{b}\in\{\xi_\beta^{\pm 1}\}$ on distinct surviving lifetimes $\alpha\ne\beta$, and $U_{i_*}$ corresponds to $(\widetilde{R}_h^{(t)})^{\tau_h}$ at some surviving slot $h\in\{1,\dots,L\}$ involving no retired lifetimes, so $q_{ab}(U_{i_*})=\tau_h\,q_{\tilde{a}\tilde{b}}(\widetilde{R}_h^{(t)})$. Abbreviate $q=q_{\tilde{a}\tilde{b}}$ on $\widehat{F}$ and let $v_s=(q(\widetilde{R}_1^{(s)}),\dots,q(\widetilde{R}_L^{(s)}))\tr\in\Z^L$ after slide $s$. Because $\widetilde{R}_{j_s}^{\sigma_s}\widetilde{R}_{i_s}$ is conjugate to $\widetilde{R}_{i_s}\widetilde{R}_{j_s}^{\sigma_s}$ in $\widehat{F}$, conjugacy invariance, oddness, and Lemma~\ref{lem:q-defect} give for every slide $1\le s\le t$:
\begin{equation}\label{eq:vs-evolution}
\begin{aligned}
v_s&=M_s v_{s-1}+\epsilon_s e_{i_s},\\
\epsilon_s&=q\bigl(\widetilde{R}_{i_s}^{(s-1)}(\widetilde{R}_{j_s}^{(s-1)})^{\sigma_s}\bigr)-q(\widetilde{R}_{i_s}^{(s-1)})-\sigma_s q(\widetilde{R}_{j_s}^{(s-1)})\in\{-2,-1,0,1,2\}.
\end{aligned}
\end{equation}
For any sign $\zeta\in\{\pm 1\}$, set $w_t=\zeta e_h\tr$ and propagate backwards by $w_{s-1}=w_s M_s$ ($1\le s\le t$), so $w_0=w_t W$ is also a signed coordinate row vector $\pm e_k\tr$. Since $i_s\ne j_s$, we have $w_{s-1}e_{i_s}=w_s(I_L+\sigma_s e_{i_s}e_{j_s}\tr)e_{i_s}=w_s e_{i_s}=:c_s\in\Z$, and telescoping $w_s v_s-w_{s-1}v_{s-1}=w_s(M_s v_{s-1}+\epsilon_s e_{i_s})-w_s M_s v_{s-1}=c_s\epsilon_s$ yields
\begin{equation}\label{eq:q-telescope}
w_t v_t - w_0 v_0 = \sum_{s=1}^t c_s\epsilon_s.
\end{equation}
Applying Lemma~\ref{lem:envelope-identities}(2) to $w_{t-d}=w_t M_t\cdots M_{t-d+1}$ from the right end ($d=t-s$, bounding $|c_s|=|w_s e_{i_s}|\le F_{t-s+1}$) and to $w_d=w_0 M_1^{-1}\cdots M_d^{-1}$ from the left end ($d=s-1$, bounding $|c_s|=|w_{s-1}e_{i_s}|\le F_s$) gives
\begin{equation}\label{eq:cs-fib-bound}
|c_s|\le F_{\min(s,t+1-s)}\qquad (1\le s\le t).
\end{equation}
Before any free moves, slots $r+1,\dots,L$ are singletons with $q(\xi_\ell)=0$; for $1\le \ell\le r$, either $\alpha,\beta\in\{1,\dots,r\}$ so $|q(\widetilde{R}_\ell^{\mathrm{init}})|\le Q(R)$, or at least one of $\xi_\alpha,\xi_\beta$ lies in $\{r+1,\dots,L\}$ and therefore never appears in $\widetilde{R}_\ell^{\mathrm{init}}\in F(\xi_1,\dots,\xi_r)$, giving $q(\widetilde{R}_\ell^{\mathrm{init}})=0\le Q(R)$. Thus $|w_0 v_0|\le Q(R)$, and~\eqref{eq:q-telescope}--\eqref{eq:cs-fib-bound} yield $|q_{ab}(U_{i_*})|\le Q(R)+2S_t$, whence $Q(U)\le Q(R)+2S_t$. Reversing the path exchanges $R$ and $U$ at identical slide count $t$, proving $|Q(U)-Q(R)|\le 2S_t$ and completing~(1).

For~(2), let $R=O_X$, so before any free moves every slot $1\le \ell\le L$ holds the positive singleton $\widetilde{R}_\ell^{\mathrm{init}}=\xi_\ell$, and $v_0=0$. If $t=0$ then $Q(U)=0=B_0$. Suppose $t\ge 1$ and, for contradiction, that $w_t v_t=2S_t$ for some $w_t=\zeta e_h\tr$ and $\tilde{a},\tilde{b}$. Because $w_t v_t=\sum_{s=1}^t c_s\epsilon_s$ with $|c_s|\le F_{\min(s,t+1-s)}$ and $|\epsilon_s|\le 2$, attaining $2S_t$ forces
\begin{equation}\label{eq:saturation-cond}
|c_s|=F_{\min(s,t+1-s)}\ge 1\quad\text{and}\quad \epsilon_s=2\sign(c_s)\qquad\text{for all }1\le s\le t.
\end{equation}
Write $w_0=\gamma e_k\tr$ ($\gamma\in\{\pm 1\}$, $1\le k\le L$). Since $c_1=w_0 e_{i_1}\ne 0$, the first recipient must be $i_1=k$ with $c_1=\gamma$. Let $1\le r_*\le t$ be the maximal prefix length for which $i_1=i_2=\dots=i_{r_*}=k$. Forward propagation is $w_s=w_{s-1}M_s^{-1}=w_{s-1}-\sigma_s c_s e_{j_s}\tr$. For $1\le s\le r_*$, $j_s\ne k$ keeps $w_s e_k=w_0 e_k=\gamma$, so $c_s=\gamma$ and $\epsilon_s=2\gamma$. Moreover, no slot $\ell\ne k$ has received a slide prior to step $s\le r_*$, so $\widetilde{R}_\ell^{(s-1)}$ is still conjugate in $\widehat{F}$ to $\xi_\ell$, and the second factor $(\widetilde{R}_{j_s}^{(s-1)})^{\sigma_s}$ in~\eqref{eq:vs-evolution} is conjugate to $\xi_{j_s}^{\sigma_s}$. Define $\rho_\ell=+1$ if $\xi_\ell\in\{\tilde{a},\tilde{b}\}$, $\rho_\ell=-1$ if $\xi_\ell\in\{\tilde{a}^{-1},\tilde{b}^{-1}\}$, and $\rho_\ell=0$ otherwise. Applying Lemma~\ref{lem:singleton-sign} to $(\widetilde{R}_{j_s}^{(s-1)})^{\sigma_s}$ with error $\epsilon_s=2\gamma$ forces $\xi_{j_s}^{\sigma_s}\in\{\tilde{a},\tilde{b}\}$ when $\gamma=+1$ and $\xi_{j_s}^{\sigma_s}\in\{\tilde{a}^{-1},\tilde{b}^{-1}\}$ when $\gamma=-1$; in all four sign pairs $(\gamma,\sigma_s)\in\{\pm 1\}^2$, this says precisely that $\rho_{j_s}\ne 0$ and $\sigma_s\gamma=\rho_{j_s}$. Consequently, at step $s\le r_*$, coordinate $j_s$ of $w_s$ changes by $-\sigma_s c_s=-\sigma_s\gamma=-\rho_{j_s}$. Writing $n_\ell\ge 0$ for the number of times slot $\ell\ne k$ donates during steps $1,\dots,r_*$ (with $n_{j_1}\ge 1$ and $\rho_{j_1}\ne 0$), we obtain
\[
w_{r_*}e_k=\gamma,\qquad w_{r_*}e_\ell=-n_\ell\rho_\ell\quad (\ell\ne k).
\]
If $r_*=t$, then $w_t$ has nonzero entries at both $k$ ($w_t e_k=\gamma$) and $j_1\ne k$ ($w_t e_{j_1}=-n_{j_1}\rho_{j_1}\ne 0$), contradicting $w_t=\zeta e_h\tr$. If $r_*<t$, let $\ell=i_{r_*+1}\ne k$ be the first new recipient. By~\eqref{eq:saturation-cond}, $c_{r_*+1}=w_{r_*}e_\ell=-n_\ell\rho_\ell\ne 0$, so $n_\ell\ge 1$, $\rho_\ell\in\{\pm 1\}$, and $\epsilon_{r_*+1}=2\sign(c_{r_*+1})=-2\rho_\ell$. Yet at step $r_*+1$, slot $\ell$ has still never received a slide, so the \emph{first} factor $\widetilde{R}_\ell^{(r_*)}$ in~\eqref{eq:vs-evolution} is conjugate to $\xi_\ell$ (with exponent $+1$); by Lemma~\ref{lem:singleton-sign}, error $-2\rho_\ell$ would require $\rho_\ell=-\rho_\ell$, impossible. Therefore $w_t v_t<2S_t$, and since $w_t v_t\in\Z$, we conclude $w_t v_t\le 2S_t-1=B_t$. Maximizing over $h,\zeta,\tilde{a},\tilde{b}$ gives $Q(U)\le B_t$.
\end{proof}

\begin{remark}\label{rem:exponent-necessity}
The terminal identity-exponent constraint $E_U=I_r$ is essential in Proposition~\ref{prop:two-ended-q}. In $F(x,y)^2$ (writing $X=x^{-1},Y=y^{-1}$), two positive slides from $O_2=(x,y)$ into row~$1$ using conjugated copies of row~$2$ produce
\[
\bigl(\mathtt{xyXXYxyxyxxyXXY},\,y\bigr),
\]
whose first row is cyclically reduced of exponent vector $(1,2)$ with four occurrences of $xy$ and none of $YX$, so $q_{xy}=4=2S_2>3=B_2$. For the first slide append the conjugate of $y$ by $yx^2$. Conjugate the resulting first row by $(xyx)^{-1}$ to obtain $\mathtt{xyXXYxyx}$, then append the same conjugate of $y$ again.
\end{remark}

\subsection{Cut-and-conjugate realization of \texorpdfstring{$4F_{m+2}-5$}{4F(m+2)-5}}\label{subsec:attain}

We now construct the rank-two family $A_m\in F(x,y)^2$ ($m\ge 1$) attaining $B_{2m}=4F_{m+2}-5$ in $2m$ ordinary slides from $O_2=(x,y)$. Throughout this subsection we write $X=x^{-1}$ and $Y=y^{-1}$ for brevity in explicit words.

Given a nonempty cyclically reduced word $w=w_1\cdots w_n\in F(x,y)$ and a letter $c\in\{x,X\}$ such that $cc$ occurs cyclically in $w$ (meaning $w_k=w_{k+1}=c$ for some $1\le k\le n-1$, or $w_n=w_1=c$ at the closing turn), define the \emph{first cyclic cut of $w$ at $cc$} as follows: if $1\le k\le n-1$ is the least index with $w_k=w_{k+1}=c$, put $p=w_1\cdots w_k$ and $u=w_{k+1}\cdots w_n w_1\cdots w_k$; otherwise $w_n=w_1=c$ and we put $p=1$ and $u=w$. Writing $w=p d$ as a reduced concatenation, we have $u=d p$ without cancellation in both cases, $u$ is cyclically reduced, $\mathrm{first}(u)=\mathrm{last}(u)=c$, and $u$ is the explicit group conjugate
\begin{equation}\label{eq:cut-conjugate}
u = p^{-1} w p.
\end{equation}

Write the recipient and signed donor as $R_i=p d$ and $R_{3-i}^{\sigma}=h f$, respectively, with $\sigma\in\{+1,-1\}$. Take $u=d p$ and $v=f h$ using the specified cuts. Use empty prefixes when no cut is requested. Given the connecting word $g$, put $t=g h^{-1}$. The following sequence replaces $R_i$ by
\begin{equation}\label{eq:ugvg}
R'_i = u\,g\,v\,g^{-1}
\end{equation}
and leaves $R_{3-i}$ unchanged at a cost of \emph{one} slide:
\begin{enumerate}
\item conjugate row $i$ by $p^{-1}$ ($R_i\mapsto p^{-1}R_i p=u$, cost $0$);
\item if $\sigma=-1$, invert row $3-i$ ($R_{3-i}\mapsto R_{3-i}^{-1}$, cost $0$);
\item conjugate row $3-i$ by $t=g h^{-1}$ (cost $0$), which sends $R_{3-i}^\sigma$ to $t R_{3-i}^\sigma t^{-1}=\allowbreak g(h^{-1}R_{3-i}^\sigma h)g^{-1}=\allowbreak g v g^{-1}$;
\item right-multiply row $i$ by row $3-i$ ($u\mapsto u g v g^{-1}$, cost $1$ slide);
\item conjugate row $3-i$ by $t^{-1}$ (cost $0$) and, if $\sigma=-1$, invert row $3-i$ (cost $0$), restoring row $3-i$ to $R_{3-i}$.
\end{enumerate}

Fix $m\ge 1$ and start from $O_2=(x,y)$. Execute a \emph{forward pass} through indices $j=1,2,\dots,m$ with positive donor sign $\sigma=+1$, followed by a \emph{return pass} through indices $j=m,m-1,\dots,1$ with inverse donor sign $\sigma=-1$. At index $j$, row $i=1$ receives if $j$ is odd and row $i=2$ receives if $j$ is even, always from donor row $3-i$; set $c=x$ for odd $j$ and $c=X$ for even $j$. Table~\ref{tab:am-cuts} specifies $(u,v,g)$ for all $2m$ steps, denoting the terminal pair by $A_m$ (and setting $A_0=O_2$).

\begin{table}[ht]
\centering
\caption{Cut-and-conjugate specification of $A_m$ ($m\ge 1$, $X=x^{-1}$, $Y=y^{-1}$, $c=x$ for odd $j$, $c=X$ for even $j$) and exact step defects for $q_{xy}$ and $r$.}\label{tab:am-cuts}
{\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}llllrr@{}}
\toprule
Step & Recipient $u$ & Signed donor $v$ & $g$ & $\Delta q_{xy}$ & $\Delta r$ \\
\midrule
Forward $j=1$ & $x$ & $y$ & $y x^2$ & $+2$ & $+1$ \\
Forward $j=2$ ($m\ge 2$) & $y$ & cut at $XX$ & $x^2 Y$ & $-1$ & $-1$ \\
Return $j=1$ ($m=1$) & cut at $xx$ & $Y$ & $y X^2$ & $+1$ & $+1$ \\
All other steps & cut at $cc$ & cut at $cc$ & $y x^2 Y$ & $2(-1)^{j-1}$ & $(-1)^{j-1}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{lemma}\label{lem:am-properties}
For every $m\ge 1$, each of the $2m$ steps in Table~\ref{tab:am-cuts} is well-defined (every requested $cc$ cut exists), exhibits zero free cancellation in the concatenation $u g v g^{-1}$ and at its closing turn, produces a cyclically reduced word containing both $xx$ and $XX$ as contiguous subwords, and achieves the step errors $\Delta q_{xy}=q_{xy}(u g v g^{-1})-q_{xy}(u)-q_{xy}(v)$ and $\Delta r=r(u g v g^{-1})-r(u)-r(v)$ listed in Table~\ref{tab:am-cuts}.
\end{lemma}

\begin{proof}
At Forward $j=1$, $u=x$, $v=y$, $g=yx^2$, and $g^{-1}=X^2 Y$ give $R'_1=x\cdot yx^2\cdot y\cdot X^2 Y=\mathtt{xyxxyXXY}$, which has no adjacent inverse letters, starts with $x$ and ends with $Y$, contains both $xx$ and $XX$, and has cyclic turns $(x,y),(y,x),(x,x),(x,y),(y,X),(X,X),(X,Y),(Y,x)$, giving $\Delta q_{xy}=+2$ (from two $xy$ turns) and $\Delta r=4\cdot(1/4)=+1$.

If $m=1$, Return $j=1$ cuts $R_1=\mathtt{xyxxyXXY}$ at $xx$ ($p=\mathtt{xyx}$, $u=\mathtt{xyXXYxyx}$, beginning and ending in $x$), takes $v=Y$, $g=yX^2$, and $g^{-1}=x^2 Y$, and forms $u g v g^{-1}=\mathtt{xyXXYxyxyXXYxxY}$. The four boundary turns $(u\to g)=(x,y)$, $(g\to v)=(X,Y)$, $(v\to g^{-1})=(Y,x)$, and closing $(g^{-1}\to u)=(Y,x)$ involve no inverse pairs; removing the closing turn $(x,x)$ of $u$ loses $0$; the internal turns of $g=yXX$ and $g^{-1}=xxY$ contribute $0$ to $L_{xy}$ and cancel in $L_r$ because $L_r(g^{-1})=-L_r(g)$; and the four boundary turns contribute $+1$ to $q_{xy}$ (from $(x,y)$) and $4\cdot(1/4)=+1$ to $r$.

If $m\ge 2$, Forward $j=2$ takes $u=y$, cuts $R_1=\mathtt{xyxxyXXY}$ at $XX$ ($v=\mathtt{XYxyxxyX}$, beginning and ending in $X$), and uses $g=x^2 Y$, $g^{-1}=y X^2$. The boundary turns $(y,x)$, $(Y,X)$, $(X,y)$, and closing $(X,y)$ have no cancellation, $u g v g^{-1}$ contains $xx$ (in $g$) and $XX$ (in $g^{-1}$), removing $(X,X)$ from $v$ loses $0$, internal turns of $g$ and $g^{-1}$ contribute $0$ to $L_{xy}$ and cancel in $L_r$, and the four boundary turns contribute $-1$ to $q_{xy}$ (from $(Y,X)$) and $4\cdot(-1/4)=-1$ to $r$.

After Forward $j=2$ (when $m\ge 2$), \emph{both} $R_1$ and $R_2$ are cyclically reduced and contain both $xx$ and $XX$. Because $(xx)^{-1}=XX$ and $(XX)^{-1}=xx$, the inverse of any word containing both $xx$ and $XX$ also contains both $xx$ and $XX$. Inductively, at every remaining step, both requested $cc$ cuts ($c\in\{x,X\}$) exist, yielding cyclically reduced $u$ and $v$ with $\mathrm{first}(u)=\mathrm{last}(u)=\mathrm{first}(v)=\mathrm{last}(v)=c$. With $g=y x^2 Y$ and $g^{-1}=y X^2 Y$, the four boundary turns of $u g v g^{-1}$ are two copies of $(c,y)$ and two copies of $(Y,c)$, none of which cancels because $c\in\{x,X\}$; moreover $g$ supplies $xx$ and $g^{-1}$ supplies $XX$ intact. Removing the two closing turns $(c,c)$ of $u$ and $v$ loses $0$ in both $q_{xy}$ and $r$; the internal turns of $g=yxxY$ ($(y,x),(x,x),(x,Y)$) and $g^{-1}=yXXY$ ($(y,X),(X,X),(X,Y)$) all have $\tau_{xy}=0$ and satisfy $L_r(g)+L_r(g^{-1})=0$. For odd $j$ ($c=x$), the two $(x,y)$ and two $(Y,x)$ boundary turns contribute $\Delta q_{xy}=+2$ and $\Delta r=4\cdot(1/4)=+1$; for even $j$ ($c=X$), the two $(X,y)$ and two $(Y,X)$ boundary turns contribute $\Delta q_{xy}=-2$ and $\Delta r=4\cdot(-1/4)=-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cyclic-extremum}]
For any $r\ge 2$, $m\ge 1$, $d\in\{d_{\AC},d_{\SAC},d_{\AC}^\pm,d_{\SAC}^\pm\}$, and $R\in F(X)^r$ with $E_R=I_r$ and $d(O_r,R)=t\le 2m$, Proposition~\ref{prop:two-ended-q}(2) and Lemma~\ref{lem:envelope-identities}(1) give
\[
Q(R)\le B_t\le B_{2m}=4F_{m+2}-5.
\]

For the reverse inequality and~\eqref{eq:am-exact-dist}, take $A_m\in F(x,y)^2$ from Table~\ref{tab:am-cuts}, padded when $r>2$ by $(x_3,\dots,x_r)$ (whose extra rows remain untouched singletons throughout the $2m$ slides). On the two active coordinates, the forward pass applies $M_j=I_2+e_{i_j}e_{3-i_j}\tr$ ($j=1,\dots,m$, $i_j=1$ for odd $j$ and $i_j=2$ for even $j$) and the return pass applies $M_j^{-1}=I_2-e_{i_j}e_{3-i_j}\tr$ ($j=m,\dots,1$) in exact reverse order, so $W=M_1^{-1}\cdots M_m^{-1}M_m\cdots M_1=I_2$ and $E_{A_m}=I_r$. In the notation of~\eqref{eq:q-telescope} with $L=2$ and $w_{2m}=e_1\tr=w_0$, propagate $w_s$ forward along $j=1,\dots,m$ via $w_j=w_{j-1}M_j^{-1}=w_{j-1}-(w_{j-1}e_{i_j})e_{3-i_j}\tr$:
\begin{itemize}
\item at $j=0$, $w_0=(1,0)$; at $j=1$ ($i_1=1$), $c_1=+1=+F_1$ and $w_1=(1,-1)$;
\item at $j=2$ ($i_2=2$), $c_2=-1=-F_2$ and $w_2=(2,-1)$;
\item by induction on $1\le j\le m$, before odd step $j$ one has $w_{j-1}=(F_j,-F_{j-1})$, giving $c_j=w_{j-1}e_1=+F_j=(-1)^{j-1}F_j$ and $w_j=(F_j,-F_j-F_{j-1})=(F_j,-F_{j+1})$, while before even step $j$ one has $w_{j-1}=(F_{j-1},-F_j)$, giving $c_j=w_{j-1}e_2=-F_j=(-1)^{j-1}F_j$ and $w_j=(F_{j-1}+F_j,-F_j)=(F_{j+1},-F_j)$.
\end{itemize}
Because the return pass applies $M_m^{-1},\dots,M_1^{-1}$, the backward recurrence $w_{s-1}=w_s M_s$ from $w_{2m}=e_1\tr$ mirrors the forward pass identically: at the return step of index $j$ ($s=2m+1-j$), the recipient weight is again $c_{2m+1-j}=(-1)^{j-1}F_j$.

Had every step achieved $\Delta q_{xy}=2(-1)^{j-1}$, the sum $\sum_{s=1}^{2m} c_s\epsilon_s$ would equal $2\sum_{j=1}^m F_j + 2\sum_{j=1}^m F_j = 2S_{2m}$. By Lemma~\ref{lem:am-properties} and Table~\ref{tab:am-cuts}, every step matches $2(-1)^{j-1}$ \emph{except} a single step where $|\Delta q_{xy}|=1$ instead of $2$: Return $j=1$ when $m=1$ (where $|c_2|=F_1=1$) or Forward $j=2$ when $m\ge 2$ (where $|c_2|=F_2=1$). In both cases the sole lost unit occurs at a coefficient of magnitude $1$, so
\[
q_{xy}((A_m)_1)=2S_{2m}-1=B_{2m}=4F_{m+2}-5.
\]
Thus $4F_{m+2}-5\le Q(A_m)\le B_{2m}=4F_{m+2}-5$, proving $Q(A_m)=4F_{m+2}-5$ and~\eqref{eq:extremum-formula}. Finally, if $d_{\SAC}^\pm(O_r,A_m)\le 2m-1$, Proposition~\ref{prop:two-ended-q}(2) and strict monotonicity of $(B_t)_{t\ge 0}$ (Lemma~\ref{lem:envelope-identities}(1)) would force $Q(A_m)\le B_{2m-1}<B_{2m}=Q(A_m)$, a contradiction. Hence $2m\le d_{\SAC}^\pm(O_r,A_m)\le d_{\AC}(O_r,A_m)\le 2m$, proving~\eqref{eq:am-exact-dist}.
\end{proof}

\begin{corollary}\label{cor:rotation-attain}
For every $m\ge 1$, the first row of $A_m$ also satisfies $r((A_m)_1)=S_{2m}=2(F_{m+2}-1)$.
\end{corollary}

\begin{proof}
In Table~\ref{tab:am-cuts}, every line (including the exceptional lines at $j=1,2$) has $\Delta r=(-1)^{j-1}=\sign(c_s)$, so applying the exact same transport weights $c_s=(-1)^{j-1}F_j$ to $r$ in place of $q_{xy}$ yields $r((A_m)_1)=\sum_{s=1}^{2m}|c_s|=S_{2m}$.
\end{proof}

\begin{example}\label{ex:small-am}
For $m=1,2,3$ (slide budgets $2,4,6$), the exact maxima $4F_{m+2}-5$ are $3,7,15$ (whereas $B_1,B_3,B_5$ are $1,5,11$), and $A_1=(\mathtt{xyXXYxyxyXXYxxY},y)$ has reduced lengths $(15,1)$, exponent matrix $I_2$, $q_{xy}((A_1)_1)=3$, and $r((A_1)_1)=2$.
\end{example}

\section{Ordinary and stable asymptotics for commutator powers}\label{sec:commutator-costs}

Let $C=[x,y]=xyx^{-1}y^{-1}\in F(x,y)$ and $P_N=(x C^N,y)$ for $N\in\N$. At $N=0$ we have $P_0=(x,y)=O_2$, so $d_{\SAC}^\pm(O_2,P_0)=d_{\SAC}(O_2,P_0)=d_{\AC}^\pm(O_2,P_0)=d_{\AC}(O_2,P_0)=0$. Throughout the remainder of this section we assume $N\ge 1$.

\subsection{Stable lower bound via lifetime projection}\label{subsec:stable-lower}

\begin{proposition}\label{prop:stable-rotation-bound}
For every integer $N\ge 1$, every path under $d_{\SAC}^\pm$ from $O_2=(x,y)$ to $P_N=(x C^N,y)$ uses at least $\max\{2,b_N^\circ\}$ slides, where $b_N^\circ=\min\{t\ge 0 : S_t\ge N\}$ satisfies
\begin{equation}\label{eq:bN-asymp}
2\log_\varphi N - 4 < b_N^\circ < 2\log_\varphi(N+2) + 2\qquad (N\ge 1).
\end{equation}
\end{proposition}

\begin{proof}
Suppose a $d_{\SAC}^\pm$-path of $t$ slides carries $O_2$ to $P_N$ ($N\ge 1$). Construct the ambient lifetime free group $\widehat{F}=F(\xi_1,\dots,\xi_L)$, persistent row words $\widetilde{R}_1^{(s)},\dots,\widetilde{R}_L^{(s)}$, orientation signs $\tau_1,\dots,\tau_L\in\{\pm 1\}$, and transvection product $W=M_t\cdots M_1$ exactly as in the proof of Proposition~\ref{prop:two-ended-q}. At $s=t$, two surviving lifetimes $\xi_\alpha,\xi_\beta$ ($\alpha\ne\beta$) correspond under signs $\eta_x,\eta_y\in\{\pm 1\}$ to the terminal printed generators $x,y$ of $P_N$. Define the group epimorphism $\pi\colon\widehat{F}\twoheadrightarrow F(x,y)$ sending $\xi_\alpha\mapsto x^{\eta_x}$, $\xi_\beta\mapsto y^{\eta_y}$, and $\xi_\gamma\mapsto 1$ for every $\gamma\notin\{\alpha,\beta\}$.

Evaluate $r\circ\pi$ on the tracked rows by setting the vector $v_s\in\R^L$ to have entries $(v_s)_\ell=r(\pi(\widetilde{R}_\ell^{(s)}))$ for $1\le \ell\le L$. Before any free moves, every slot $\ell\in\{1,\dots,L\}$ holds $\widetilde{R}_\ell^{\mathrm{init}}=\xi_\ell$, so $\pi(\widetilde{R}_\ell^{\mathrm{init}})\in\{x^{\pm 1},y^{\pm 1},1\}$ and $v_0=0$. Because $\pi$ is a homomorphism, each zero-cost conjugation leaves $v$ invariant, and at slide $s$ ($1\le s\le t$) Lemma~\ref{lem:rotation-defect} gives
\[
\begin{aligned}
v_s&=M_s v_{s-1}+\epsilon_s e_{i_s},\\
|\epsilon_s|&=\bigl|r\bigl(\pi(\widetilde{R}_{i_s}^{(s-1)})\pi(\widetilde{R}_{j_s}^{(s-1)})^{\sigma_s}\bigr)-r(\pi(\widetilde{R}_{i_s}^{(s-1)}))-\sigma_s r(\pi(\widetilde{R}_{j_s}^{(s-1)}))\bigr|\le 1.
\end{aligned}
\]
At $s=t$, let slot $h$ be the surviving active slot holding $x C^N$; since $\widetilde{R}_h^{(t)}$ involves only $\xi_\alpha,\xi_\beta$, we have $\pi(\widetilde{R}_h^{(t)})=(x C^N)^{\tau_h}$, whence $(v_t)_h=\tau_h\,r(x C^N)=\tau_h N$ by Lemma~\ref{lem:rotation-defect}. Setting $w_t=\tau_h e_h\tr$ and $w_{s-1}=w_s M_s$, both $w_t$ and $w_0=w_t W$ are signed unit vectors, and~\eqref{eq:q-telescope}--\eqref{eq:cs-fib-bound} with $v_0=0$ and $|\epsilon_s|\le 1$ give
\[
N = w_t v_t = \sum_{s=1}^t c_s\epsilon_s \le \sum_{s=1}^t F_{\min(s,t+1-s)} = S_t.
\]
Thus $t\ge b_N^\circ$ (and $t\ge 1$ since $N\ge 1>0=S_0$), while Proposition~\ref{prop:two-ended-q}(1) already excludes $t=1$, so $t\ge\max\{2,b_N^\circ\}$.

To verify~\eqref{eq:bN-asymp}, use Binet's formula $F_n=(\varphi^n-(-\varphi)^{-n})/\sqrt{5}$, $2/\sqrt{5}<1$, and $\varphi^{3/2}/\sqrt{5}=\sqrt{(2\varphi+1)/5}<1$. By~\eqref{eq:St-closed}, for even $t=2k\ge 2$ we have $S_t=2F_{k+2}-2\le(2/\sqrt{5})(\varphi^{k+2}+\varphi^{-3})-2<\varphi^{k+2}=\varphi^{t/2+2}$, while for odd $t=2k+1\ge 1$ (so $k+4=t/2+7/2$) we have $S_t=F_{k+4}-2\le(\varphi^{k+4}+\varphi^{-4})/\sqrt{5}-2=(\varphi^{3/2}/\sqrt{5})\varphi^{t/2+2}+\varphi^{-4}/\sqrt{5}-2<\varphi^{t/2+2}$. Putting $t=b_N^\circ\ge 1$ gives $N\le S_t<\varphi^{t/2+2}$, whence $b_N^\circ>2\log_\varphi N-4$. Conversely, setting $k=\lceil\log_\varphi(N+2)\rceil\ge 2$ and using $F_n\ge\varphi^{n-2}$ ($n\ge 2$) gives $S_{2k}=2F_{k+2}-2>F_{k+2}-2\ge\varphi^k-2\ge N$, so $b_N^\circ\le 2k<2\log_\varphi(N+2)+2$.
\end{proof}

\subsection{Explicit-conjugation ordinary upper bounds}\label{subsec:ordinary-upper}

We next construct ordinary two-row paths from $O_2$ to $P_N$ without auxiliary generators. Every step is written using literal group conjugations in $F(x,y)$ so that internal cancellations between powers of $C$ and generators require no visible-substring assumptions.

For any pair $(a,b)\in F(x,y)^2$ satisfying $[a,b]=aba^{-1}b^{-1}=C$ and any integer vector $(p,q)\in\Z^2$, define the ordered tuple
\begin{equation}\label{eq:Rabpq}
R(a,b;p,q)=(C^p a,\, C^q b)\in F(x,y)^2.
\end{equation}
Here $(a,b,p,q)$ are explicit parameters tracked by the construction. Directly, $[a,b]=C$ implies $ab=Cba$, $ba=C^{-1}ab$, $[ab^\sigma,b]=ab^\sigma b b^{-\sigma}a^{-1}b^{-1}=aba^{-1}b^{-1}=C$, and $[a,ba^\sigma]=a(ba^\sigma)a^{-1}(a^{-\sigma}b^{-1})=aba^{-1}b^{-1}=C$ for both signs $\sigma\in\{+1,-1\}$.

\begin{lemma}\label{lem:commutator-lifts}
Let $(a,b)\in F(x,y)^2$ satisfy $[a,b]=C$, and let $(p,q)\in\Z^2$. Each of the following four operations on $R(a,b;p,q)$ is realized in $F(x,y)^2$ using \emph{one} slide together with cost-$0$ row inversions and row conjugations, and preserves the commutator relation $[\tilde{a},\tilde{b}]=C$ on the updated underlying pair $(\tilde{a},\tilde{b})$:
\begin{enumerate}
\item \emph{First-row signed linear lift $\mathcal{L}_{1,\sigma}$ ($\sigma\in\{\pm 1\}$):} $R(a,b;p,q)\mapsto R(ab^\sigma,b;p+\sigma q,q)$.
\item \emph{Second-row signed linear lift $\mathcal{L}_{2,\sigma}$ ($\sigma\in\{\pm 1\}$):} $R(a,b;p,q)\mapsto R(a,ba^\sigma;p,q+\sigma p)$.
\item \emph{First-row affine positive lift $\widetilde{\mathcal{L}}_{1,+}$:} $R(a,b;p,q)\mapsto R(ab,b;p+q-1,q)$.
\item \emph{Second-row affine positive lift $\widetilde{\mathcal{L}}_{2,+}$:} $R(a,b;p,q)\mapsto R(a,ba;p,q+p+1)$.
\end{enumerate}
In particular, $\mathcal{L}_{1,-1}$ and $\mathcal{L}_{2,-1}$ are the exact set-theoretic inverses on parameter data of $\mathcal{L}_{1,+1}$ and $\mathcal{L}_{2,+1}$, respectively.
\end{lemma}

\begin{proof}
Write $(R_1,R_2)=(C^p a, C^q b)$.
\begin{enumerate}
\item Put $h=C^{-q}$ if $\sigma=+1$ and $h=1$ if $\sigma=-1$. In $F(x,y)$, when $\sigma=+1$ we have $h R_2^\sigma h^{-1}=C^{-q}(C^q b)C^q=b C^q$, and when $\sigma=-1$ we have $h R_2^\sigma h^{-1}=(C^q b)^{-1}=b^{-1}C^{-q}$; thus $h R_2^\sigma h^{-1}=b^\sigma C^{\sigma q}$ for both signs. Appending this conjugated signed donor to row~$1$ (cost $1$ slide, restoring row~$2$ to $C^q b$) turns row~$1$ into $C^p a b^\sigma C^{\sigma q}$, and conjugating row~$1$ by $C^{\sigma q}$ (cost $0$) yields $C^{\sigma q}(C^p a b^\sigma C^{\sigma q})C^{-\sigma q}=C^{p+\sigma q}(a b^\sigma)$.
\item Symmetrically, put $h'=C^{-p}$ if $\sigma=+1$ and $h'=1$ if $\sigma=-1$, so $h' R_1^\sigma (h')^{-1}=a^\sigma C^{\sigma p}$. Appending this conjugated signed donor to row~$2$ (cost $1$ slide, restoring row~$1$) yields $C^q b a^\sigma C^{\sigma p}$, and conjugating row~$2$ by $C^{\sigma p}$ (cost $0$) produces $C^{q+\sigma p}(b a^\sigma)$.
\item Conjugate row~$1$ by $C^{-p}$ ($C^p a\mapsto C^{-p}(C^p a)C^p=a C^p$, cost $0$), right-multiply row~$1$ directly by row~$2$ ($a C^p\mapsto a C^p\cdot C^q b=a C^{p+q}b$, cost $1$ slide), and conjugate row~$1$ by $a^{-1}$ ($a C^{p+q}b\mapsto a^{-1}(a C^{p+q}b)a=C^{p+q}ba$, cost $0$). Using $ba=C^{-1}ab$ in $F(x,y)$, we have $C^{p+q}ba=C^{p+q-1}(ab)$.
\item Conjugate row~$2$ by $C^{-q}$ ($C^q b\mapsto b C^q$, cost $0$), right-multiply row~$2$ directly by row~$1$ ($b C^q\mapsto b C^{q+p}a$, cost $1$ slide), and conjugate row~$2$ by $b^{-1}$ ($b C^{q+p}a\mapsto C^{q+p}ab$, cost $0$). Using $ab=Cba$ in $F(x,y)$, we have $C^{q+p}ab=C^{q+p+1}(ba)$.\qedhere
\end{enumerate}
\end{proof}

\begin{proposition}\label{prop:ordinary-upper}
For every integer $N\ge 1$, let $m\ge 2$ be the unique integer satisfying $F_m\le N<F_{m+1}$. Then
\begin{equation}\label{eq:prop-ord-upper}
d_{\AC}(O_2,P_N)\le \min\bigl\{4m+2,\,2\lceil N/2\rceil\bigr\}\le 4\log_\varphi N+10.
\end{equation}
\end{proposition}

\begin{proof}
We first prove $d_{\AC}(O_2,P_N)\le 4m+2$. Use the greedy Fibonacci expansion~\cite{Zeckendorf1972} (see also Riley~\cite[Section~2, equation~(1)]{Riley2005}). Write $N=\sum_{j=1}^m u_j F_j$ with binary digits $u_j\in\{0,1\}$ (taking $u_1=0$ and $u_m=1$). Indeed, subtract the largest $F_j$ with $j\ge2$ at most the positive remainder. The new remainder is less than $F_{j+1}-F_j=F_{j-1}$, so this process terminates without reusing any index. For $j\ge 1$, set $i_j=2$ if $j$ is odd and $i_j=1$ if $j$ is even, put $M_j=I_2+e_{i_j}e_{3-i_j}\tr$, and let $H_j=M_j M_{j-1}\cdots M_1$.

Define a $2m$-slide operator $\mathcal{T}_u$ on any parameterized tuple $R(a,b;p_0,q_0)$ with $[a,b]=C$ as follows:
\begin{itemize}
\item For $j=1,2,\dots,m$ in increasing order, apply $\mathcal{L}_{i_j,+1}$ if $u_j=0$ and $\widetilde{\mathcal{L}}_{i_j,+}$ if $u_j=1$ ($m$ slides).
\item For $j=m,m-1,\dots,1$ in decreasing order, apply $\mathcal{L}_{i_j,-1}$ ($m$ slides).
\end{itemize}
Because $\mathcal{L}_{i_j,+1}$ and $\widetilde{\mathcal{L}}_{i_j,+}$ perform the identical Nielsen addition on the underlying pair $(a,b)$ and $\mathcal{L}_{i_j,-1}$ undoes it, the $m$ return steps restore the underlying pair literally to $(a,b)$. Meanwhile, by Lemma~\ref{lem:commutator-lifts}, step $j$ of the forward pass updates the exponent column $k=(p,q)\tr$ by $k_j=M_j k_{j-1}+u_j(-1)^{j-1}e_{i_j}$ (adding $+u_j e_2$ when $j$ is odd and $-u_j e_1$ when $j$ is even), and the return pass multiplies $k_m$ on the left by $M_1^{-1}\cdots M_m^{-1}=H_m^{-1}$, yielding terminal exponent vector
\[
k_{2m}=k_0+\sum_{j=1}^m u_j z_j,\qquad z_j:=H_j^{-1}(-1)^{j-1}e_{i_j}.
\]
We claim $z_j=(-F_{j-1},F_j)\tr$ for every $j\ge 1$. Directly,
\[
\begin{aligned}
z_1&=\begin{pmatrix}1&0\\-1&1\end{pmatrix}\begin{pmatrix}0\\1\end{pmatrix}=\begin{pmatrix}0\\1\end{pmatrix}=\begin{pmatrix}-F_0\\F_1\end{pmatrix},\\
z_2&=\begin{pmatrix}1&0\\-1&1\end{pmatrix}\begin{pmatrix}1&-1\\0&1\end{pmatrix}\begin{pmatrix}-1\\0\end{pmatrix}=\begin{pmatrix}-1\\1\end{pmatrix}=\begin{pmatrix}-F_1\\F_2\end{pmatrix}.
\end{aligned}
\]
For every $j\ge 1$, direct $2\times 2$ multiplication checks that the vectors $M_{j+1}^{-1}M_{j+2}^{-1}(-1)^{j+1}e_{i_{j+2}}$ and $M_{j+1}^{-1}(-1)^j e_{i_{j+1}}+(-1)^{j-1}e_{i_j}$ both equal $(-1,1)\tr$: when $j$ is odd,
\[
\begin{pmatrix}1&-1\\0&1\end{pmatrix}\begin{pmatrix}1&0\\-1&1\end{pmatrix}e_2=\begin{pmatrix}-1\\1\end{pmatrix}=\begin{pmatrix}1&-1\\0&1\end{pmatrix}(-e_1)+e_2,
\]
and when $j$ is even,
\[
\begin{pmatrix}1&0\\-1&1\end{pmatrix}\begin{pmatrix}1&-1\\0&1\end{pmatrix}(-e_1)=\begin{pmatrix}-1\\1\end{pmatrix}=\begin{pmatrix}1&0\\-1&1\end{pmatrix}e_2-e_1.
\]
Left-multiplying by $H_j^{-1}$ gives $z_{j+2}=z_{j+1}+z_j$, proving $z_j=(-F_{j-1},F_j)\tr$ by induction. Putting $p_*=-\sum_{j=1}^m u_j F_{j-1}$, $\mathcal{T}_u$ sends $R(a,b;p_0,q_0)$ to $R(a,b;p_0+p_*,q_0+N)$ in $2m$ slides.

Now build two $(2m+1)$-slide ordinary paths to a common state:
\begin{enumerate}
\item Starting from $O_2=(x,y)=R(x,y;0,0)$, apply $\mathcal{T}_u$ ($2m$ slides) to reach $R(x,y;p_*,N)$, then apply $\mathcal{L}_{1,+1}$ ($1$ slide) to reach $R(xy,y;p_*+N,N)=(C^{p_*+N}xy,\,C^N y)$.
\item Starting from $P_N=(x C^N,y)$, conjugate row~$1$ by $x^{-1}$ ($x^{-1}(x C^N)x=C^N x$, cost $0$) to obtain $R(x,y;N,0)$, apply $\mathcal{L}_{1,+1}$ ($1$ slide) to reach $R(xy,y;N,0)$, and apply $\mathcal{T}_u$ on the underlying pair $(xy,y)$ (which satisfies $[xy,y]=C$) ($2m$ slides) to reach $R(xy,y;N+p_*,N)=(C^{p_*+N}xy,\,C^N y)$.
\end{enumerate}
Reversing the second path and concatenating with the first gives an ordinary path from $O_2$ to $P_N$ of $4m+2$ slides. Since $F_m\ge\varphi^{m-2}$ for all $m\ge 2$, $N\ge F_m\ge\varphi^{m-2}$ implies $m\le\log_\varphi N+2$ and $4m+2\le 4\log_\varphi N+10$.

Finally, to prove $d_{\AC}(O_2,P_N)\le 2\lceil N/2\rceil$, observe first that $(x,y)\mapsto(x C,y)$ costs $2$ slides (append $xyx^{-1}$ to row~$1$ via conjugating row~$2$ by $x$, then append $y^{-1}$ via inverting row~$2$). Next set $g=x y^{-1}x^{-1}$ and $D=x^2 y x^{-2}$. Because $Dg=(x^2 y x^{-2})(x y^{-1}x^{-1})=x(xyx^{-1}y^{-1})x^{-1}=x C x^{-1}$ and $g^{-1}y^{-1}=(xyx^{-1})y^{-1}=C$, for every $n\ge 0$ we have the group identity
\begin{equation}\label{eq:step-two}
D\,g(x C^n)g^{-1}\,y^{-1}=(x C x^{-1})x C^n C = x C^{n+2}.
\end{equation}
On $(x C^n,y)$, conjugating row~$1$ by $g$ (cost $0$), appending $y^{-1}$ ($1$ slide), appending $D=x^2 y x^{-2}$ ($1$ slide), and conjugating row~$1$ by $D$ to move the trailing factor $D$ to the front (cost $0$) yields $(x C^{n+2},y)$ in $2$ slides. Iterating $\lfloor N/2\rfloor$ times from $(x,y)$ (for even $N$) or from $(x C,y)$ (for odd $N$) uses $2\lceil N/2\rceil$ slides.
\end{proof}

\subsection{Rank-two unimodular walk decomposition and ordinary lower bound}\label{subsec:ordinary-lower}

To prove the matching $4\log_\varphi(N/K_0)$ lower bound under $d_{\AC}^\pm$, consider a rank-two path (with no births or deaths, so $L=2$ in the notation of Proposition~\ref{prop:two-ended-q}) of $t\ge 1$ slides from $O_2=(x,y)$ to $P_N=(x C^N,y)$ ($N\ge 1$). Tracking the two persistent lifetimes $\xi_1,\xi_2$ and row slots $1,2$ with signs $\tau_1,\tau_2\in\{\pm 1\}$, the slide matrices $M_s=I_2+\sigma_s e_{i_s}e_{3-i_s}\tr\in\SL_2(\Z)$ ($1\le s\le t$) satisfy $W=M_t\cdots M_1\in B_2\cap\SL_2(\Z)$, where $B_2$ is the group of $2\times 2$ signed permutation matrices. Evaluating the rotation quasimorphism $r$ on $F(\xi_1,\xi_2)$, we have $v_0=(0,0)\tr$ and $v_s=M_s v_{s-1}+\epsilon_s e_{i_s}$ with $|\epsilon_s|\le 1$ (Lemma~\ref{lem:rotation-defect}). At $s=t$, one row of $P_N$ is $x C^N$ (having rotation $\pm N$ in $F(\xi_1,\xi_2)$ by the $B_2$-equivariance of Lemma~\ref{lem:rotation-defect}) and the other is $y$ (a singleton, rotation $0$). Conjugating every $M_s$ by $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ if necessary so that the $\pm N$ coordinate sits in slot~$1$, we have $v_t=(\pm N,0)\tr$.

Form the reverse-chronological suffix products in $\SL_2(\Z)$:
\begin{equation}\label{eq:Uk-walk}
U_0=I_2,\qquad U_k=U_{k-1}M_{t-k+1}=M_t M_{t-1}\cdots M_{t-k+1}\qquad (1\le k\le t),
\end{equation}
ending at $U_t=W\in B_2$. At reverse edge $k\in\{1,\dots,t\}$ (slide $s=t-k+1$ with recipient $i=i_s$ and donor $j=3-i$), right multiplication by $M_s=I_2+\sigma_s e_i e_j\tr$ leaves column $i$ unchanged and adds $\sigma_s$ times column $i$ to column $j$:
\begin{equation}\label{eq:retained-col}
u_k:=U_{k-1}e_i=U_k e_i=(a_k,b_k)\tr,\qquad U_k e_j = U_{k-1}e_j+\sigma_s u_k.
\end{equation}
Meanwhile, telescoping $v_t=\sum_{s=1}^t(M_t\cdots M_{s+1})\epsilon_s e_{i_s}$ and rewriting the index as $k=t-s+1$ gives $v_t=\sum_{k=1}^t(U_{k-1}e_{i_{t-k+1}})\epsilon_{t-k+1}$, expressing the terminal rotation vector in terms of the \emph{retained columns} $u_k$:
\begin{equation}\label{eq:retained-sum}
\sum_{k=1}^t \tilde{\epsilon}_k u_k = (\pm N,\,0)\tr,\qquad \tilde{\epsilon}_k:=\epsilon_{t-k+1}\in[-1,1].
\end{equation}

Call a vertex $U_r\in\SL_2(\Z)$ \emph{horizontal} if one of its two columns has second entry $0$ (by unimodularity, that column is $(\pm 1,0)\tr$ and the other column has second entry $\pm 1$, hence integral slope). Since $U_0=I_2$ and $U_t=W\in B_2$ are both horizontal, listing all horizontal vertices $0=k_0<k_1<\dots<k_J=t$ ($J\ge 1$) partitions $\{1,\dots,t\}$ into $J$ blocks $E_j=\{k_{j-1}+1,\dots,k_j\}$ of positive lengths $L_j=k_j-k_{j-1}\ge 1$ ($\sum_{j=1}^J L_j=t$).

\begin{lemma}\label{lem:unit-interval}
For each block $j\in\{1,\dots,J\}$, there exists an integer $n_j\in\Z$ such that at every vertex $U_r$ ($k_{j-1}\le r\le k_j$) of block $j$, every nonhorizontal column $(a,b)\tr$ ($b\ne 0$) of $U_r$ has slope $a/b\in[n_j,n_j+1]$.
\end{lemma}

\begin{proof}
Suppose first that $L_j=1$ (a single edge from horizontal $U_{k-1}$ to horizontal $U_k$). At $U_{k-1}$, one column is $(\pm 1,0)\tr$ and the other is $(a,b)\tr$ with $|b|=1$ and integral slope $m=a/b\in\Z$. If $(a,b)\tr$ were the retained column at edge $k$, the moving column would become $(\pm 1\pm a,\pm b)\tr$, leaving \emph{both} columns of $U_k$ with denominator $\pm 1\ne 0$ and contradicting horizontality of $U_k$. Thus $(\pm 1,0)\tr$ is retained and $(a,b)\tr$ moves to $(a\pm 1,b)\tr$ of slope $m'=m\pm 1$, so both nonhorizontal slopes $m,m'$ lie in $[\min(m,m'),\min(m,m')+1]$.

Assume now that $L_j\ge 2$, so every strictly interior vertex $U_r$ ($k_{j-1}<r<k_j$) has two nonhorizontal columns. Orienting both columns of $U_r$ to have positive denominators $\tilde{b}_1,\tilde{b}_2\ge 1$ preserves their slopes $s_1,s_2$ and gives $|\tilde{a}_1\tilde{b}_2-\tilde{a}_2\tilde{b}_1|=|\det U_r|=1$, whence $|s_1-s_2|=1/(\tilde{b}_1\tilde{b}_2)>0$. No integer $n\in\Z$ can satisfy $s_1<n<s_2$ (or $s_2<n<s_1$), for otherwise $1/(\tilde{b}_1\tilde{b}_2)=|s_2-s_1|=|s_2-n|+|n-s_1|\ge 1/\tilde{b}_2+1/\tilde{b}_1\ge 2/(\tilde{b}_1\tilde{b}_2)$, impossible. Because $s_1\ne s_2$ and no integer lies strictly between them, there is a \emph{unique} integer $n(r)\in\Z$ such that $\{s_1,s_2\}\subset[n(r),n(r)+1]$.

For adjacent interior vertices $U_{r-1}$ and $U_r$ ($k_{j-1}+1<r<k_j$), let $s$ be the slope of their shared retained column $u_r$. If $s\notin\Z$, then $s\in(m,m+1)$ for a unique integer $m$, forcing $n(r-1)=m=n(r)$. If $s=m\in\Z$, then $u_r=\pm(m,1)\tr$ by unimodularity; writing the moving column at $U_{r-1}$ and $U_r$ as $(a,b)\tr$ and $(a+\sigma m,b+\sigma)\tr$ ($b\ne 0$, $b+\sigma\ne 0$, $\sigma\in\{\pm 1\}$), we have $(a+\sigma m)-m(b+\sigma)=a-mb=\eta\in\{\pm 1\}$, so
\[
\frac{a}{b}-m=\frac{\eta}{b},\qquad \frac{a+\sigma m}{b+\sigma}-m=\frac{\eta}{b+\sigma}.
\]
Because $b$ and $b+\sigma$ are nonzero integers differing by $\pm 1$, they have the same sign; hence the two moving slopes lie on the same strict side of $m$, again forcing $n(r-1)=n(r)$. Put $n_j$ equal to this common integer across all interior vertices of block $j$. Finally, at the left boundary edge $k_{j-1}+1$, since $U_{k_{j-1}+1}$ has no horizontal column, the horizontal column of $U_{k_{j-1}}$ cannot be retained, so the nonhorizontal column of $U_{k_{j-1}}$ is retained into $U_{k_{j-1}+1}$ and its slope belongs to $[n_j,n_j+1]$; the right boundary edge $k_j$ is identical.
\end{proof}

\begin{lemma}\label{lem:midpoint-sum}
Let $V_0,V_1,\dots,V_h\in\SL_2(\Z)$ ($h\ge 0$) be a walk by single signed column additions, with $p_r\in\{1,2\}$ and $\eta_r\in\{\pm1\}$ ($V_r=V_{r-1}(I_2+\eta_r e_{p_r}e_{3-p_r}\tr)$) with retained columns $u'_r=V_{r-1}e_{p_r}=V_r e_{p_r}$ ($1\le r\le h$). If a linear functional $\mu\colon\R^2\to\R$ satisfies $|\mu(v)|\le 1$ on both columns of $V_0$ and on both columns of $V_h$, then
\begin{equation}\label{eq:segment-fib-sum}
\sum_{r=1}^h |\mu(u'_r)| \le \sum_{r=1}^h F_{\min(r-1,h-r)+2} \le 2\varphi^{h/2+5/2}.
\end{equation}
\end{lemma}

\begin{proof}
At $h=0$ the empty sums vanish. For $h\ge 1$, the two values of $|\mu|$ on the columns of $V_0$ are bounded by $(1,1)=(F_2,F_1)$; at each step forward, one column is retained and the other changes to a signed sum of the two previous columns, so by induction on $0\le d\le h$ the larger and smaller $|\mu|$-values on the columns of $V_d$ are bounded by $(F_{d+2},F_{d+1})$. Symmetrically, stepping backwards from $V_h$ via $V_{r-1}=V_r(I_2-\eta_r e_{p_r}e_{3-p_r}\tr)$ bounds the columns of $V_{h-d'}$ by $(F_{d'+2},F_{d'+1})$. Because $u'_r$ is simultaneously a column of $V_{r-1}$ ($d=r-1$) and a column of $V_r$ ($d'=h-r$), we have $|\mu(u'_r)|\le F_{\min(r-1,h-r)+2}$ for every $1\le r\le h$.

Put $\Sigma(h)=\sum_{r=1}^h F_{\min(r-1,h-r)+2}$. Using $\sum_{\ell=0}^{q-1}F_{\ell+2}=F_{q+3}-2$ and $F_n\le\varphi^{n-1}$ ($n\ge 1$): when $h=2q$ ($q\ge 1$), $\Sigma(2q)=2(F_{q+3}-2)<2\varphi^{q+2}<2\varphi^{h/2+5/2}$; when $h=2q+1$ ($q\ge 0$), $\Sigma(2q+1)=2(F_{q+3}-2)+F_{q+2}=F_{q+5}-4<\varphi^{q+4}<2\varphi^{q+3}=2\varphi^{h/2+5/2}$ (since $\varphi<2$).
\end{proof}

\begin{proposition}\label{prop:ordinary-lower}
For every integer $N\ge 1$ and $K_0=4\varphi^{7/2}\bigl(\frac{8}{e\log\varphi}\bigr)^2<1024$ as in~\eqref{eq:K-const}, every $d_{\AC}^\pm$-path from $O_2$ to $P_N$ uses $t\ge 4\log_\varphi(N/K_0)$ slides.
\end{proposition}

\begin{proof}
In the block decomposition $E_1,\dots,E_J$ of the suffix walk~\eqref{eq:Uk-walk}, fix for each block $1\le j\le J$ its midpoint vertex $m_j=k_{j-1}+\lfloor L_j/2\rfloor$, choose a nonhorizontal column $(a_*,b_*)\tr$ ($b_*\ne 0$) of $U_{m_j}$, set $\theta_j=a_*/b_*\in[n_j,n_j+1]$ (Lemma~\ref{lem:unit-interval}), and define $\lambda_j(a,b)=a-\theta_j b$ and $\beta(a,b)=b$.

On either horizontal endpoint $U_{k_{j-1}}$ or $U_{k_j}$ of block $j$, the horizontal column $(\pm 1,0)\tr$ has $|\lambda_j|=1$ and $|\beta|=0\le 1$, while the nonhorizontal column $(a,b)\tr$ has $|b|=1$ ($|\beta|=1$) and slope $a/b\in[n_j,n_j+1]$ (Lemma~\ref{lem:unit-interval}), giving $|\lambda_j(a,b)|=|b|\cdot|a/b-\theta_j|\le 1$. At the midpoint $U_{m_j}$, the chosen column satisfies $\lambda_j(a_*,b_*)=0$, and the other column $(a',b')\tr$ satisfies $|\lambda_j(a',b')|=|a'b_*-b'a_*|/|b_*|=1/|b_*|\le 1$ by unimodularity.

Set $(A_j,B_j)\tr=\sum_{k\in E_j}\tilde{\epsilon}_k u_k$. Because $|\tilde{\epsilon}_k|\le 1$, applying Lemma~\ref{lem:midpoint-sum} to $\beta$ across the whole block of length $L_j$ gives
\[
|B_j|\le 2\varphi^{L_j/2+5/2}<2\varphi^{L_j/2+3}.
\]
Applying Lemma~\ref{lem:midpoint-sum} to $\lambda_j$ separately on the left sub-segment of length $\lfloor L_j/2\rfloor\le L_j/2$ and the right sub-segment of length $\lceil L_j/2\rceil\le(L_j+1)/2$ gives
\[
|A_j-\theta_j B_j|\le 2\varphi^{L_j/4+5/2}+2\varphi^{(L_j+1)/4+5/2}\le 4\varphi^{L_j/4+11/4}<4\varphi^{L_j/4+3}.
\]

At each internal boundary vertex $U_{k_j}$ ($1\le j\le J-1$), the unique nonhorizontal column of $U_{k_j}$ has an integral slope $m_*$ lying in both $[n_j,n_j+1]$ and $[n_{j+1},n_{j+1}+1]$, so $|\theta_j-m_*|\le 1$ and $|\theta_{j+1}-m_*|\le 1$, whence $|\theta_{j+1}-\theta_j|\le 2$ and $|\theta_j-\theta_{j_0}|\le 2|j-j_0|$ for all $1\le j,j_0\le J$.

Choose a longest block $j_0\in\{1,\dots,J\}$ ($L_{j_0}=\max_j L_j$). By~\eqref{eq:retained-sum}, $\sum_{j=1}^J A_j=\pm N$ and $\sum_{j=1}^J B_j=0$, so subtracting $\theta_{j_0}\sum_{j=1}^J B_j=0$ yields
\begin{equation}\label{eq:block-cancel}
N=\left|\sum_{j=1}^J(A_j-\theta_j B_j)+\sum_{j\ne j_0}(\theta_j-\theta_{j_0})B_j\right|\le\sum_{j=1}^J|A_j-\theta_j B_j|+\sum_{j\ne j_0}2|j-j_0|\,|B_j|.
\end{equation}
Since every block has $L_r\ge 1$, we have $L_j\le t-(J-1)=t-J+1$ for all $j$, and for every $j\ne j_0$ we have $2L_j\le L_j+L_{j_0}\le t-(J-2)=t-J+2$, so $L_j/2\le(t-J+2)/4$. Moreover, $\sum_{j\ne j_0}|j-j_0|\le\sum_{j=1}^J|j-1|=J(J-1)/2$. Substituting the block estimates into~\eqref{eq:block-cancel} gives
\[
\begin{aligned}
N &\le 4\varphi^3 J\,\varphi^{(t-J+1)/4} + 4\varphi^3\left(\sum_{j\ne j_0}|j-j_0|\right)\varphi^{(t-J+2)/4} \\
&\le 4\varphi^{7/2}\left(J+\frac{J(J-1)}{2}\right)\varphi^{-J/4}\varphi^{t/4} \le 4\varphi^{7/2}\,J^2\varphi^{-J/4}\varphi^{t/4},
\end{aligned}
\]
using $J+J(J-1)/2=J(J+1)/2\le J^2$ for all $J\ge 1$. On $(0,\infty)$, the function $x\mapsto x^2\exp(-x(\log\varphi)/4)$ attains its global maximum at $x=8/\log\varphi$ with value $\bigl(\frac{8}{e\log\varphi}\bigr)^2$, whence $N\le K_0\varphi^{t/4}$ (numerically $K_0\approx806.19$), so $t\ge 4\log_\varphi(N/K_0)$. For an elementary check of the strict bound, $1.61<\varphi<1.62$, $e>2.7$ and $\log\varphi>2(\varphi-1)/(\varphi+1)>0.46$ (integrate $2/(1-u^2)>2$ for $0<u<(\varphi-1)/(\varphi+1)$). Thus
\[
 K_0<4(1.62)^3(1.28)(8/(2.7\cdot0.46))^2<1024.
\]
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:commutator-ordinary} and~\ref{thm:commutator-stable}]
Combine Propositions~\ref{prop:stable-rotation-bound}, \ref{prop:ordinary-upper}, and~\ref{prop:ordinary-lower} with $d_{\SAC}^\pm\le d_{\SAC}\le d_{\AC}$ and $d_{\SAC}^\pm\le d_{\AC}^\pm\le d_{\AC}$. Since $m\le\log_\varphi N+2$ and $b_N^\circ=2\log_\varphi N+O(1)$,~\eqref{eq:ordinary-sandwich} implies~\eqref{eq:ordinary-asymp}, and~\eqref{eq:stable-sandwich} traps $d_{\SAC}(O_2,P_N)$ and $d_{\SAC}^\pm(O_2,P_N)$ between $2\log_\varphi N-4$ and $4\log_\varphi N+10$ for all $N\ge 1$, giving~\eqref{eq:stable-theta}.
\end{proof}

\section{Unresolved sharp constants, exact minima, and move boundaries}\label{sec:open-problems}

Having established the exact even-budget cyclic-count maximum in Theorem~\ref{thm:cyclic-extremum} and the commutator-power bounds in Theorems~\ref{thm:commutator-ordinary} and~\ref{thm:commutator-stable}, we record the few small-exponent values that follow directly and isolate the sharp constants and exact minima that remain open.

\begin{proposition}\label{prop:small-exact}
\begin{enumerate}
\item On $F(x,y)^2$ without free row permutations, signed generator renamings, or stabilizations, every ordinary path between states with $E_R=E_U=I_2$ uses an \emph{even} number of slides.
\item For all four distances $d$ one has
\[
d(O_2,P_0)=0,\quad d(O_2,P_1)=d(O_2,P_2)=2,\quad
d(O_2,P_3)=d(O_2,P_4)=4.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1) work modulo $2$ throughout. Conjugations preserve the exponent matrix and inversions act trivially modulo $2$. On the three nonzero column vectors of $\mathbb F_2^2$, the transvection $I_2+e_i e_j\tr$ ($j=3-i$) fixes $e_i$ and exchanges $e_j$ with $e_i+e_j$. Since the endpoint matrices are both $I_2$, the product of these permutations is the identity. Its sign is $(-1)^t$, as claimed.

For~(2), $N=0$ is immediate. Recall from~\eqref{eq:St-closed} that $(S_0,S_1,S_2,S_3,S_4)=(0,1,2,3,4)$, so $b_N^\circ=N$ for $0\le N\le 4$. By~\eqref{eq:stable-sandwich}, for $N\in\{1,2\}$ we have $2=\max\{2,b_N^\circ\}\le d_{\SAC}^\pm(O_2,P_N)\le d_{\AC}(O_2,P_N)\le 2\lceil N/2\rceil=2$, and for $N=4$ we have $4=b_4^\circ\le d_{\SAC}^\pm(O_2,P_4)\le d_{\AC}(O_2,P_4)\le 2\lceil 4/2\rceil=4$.

To treat $N=3$ we use a second parity constraint, valid in every enlarged rank in Proposition~\ref{prop:two-ended-q}. Both $w_0$ and $w_t$ are signed coordinate vectors. Summing the coordinate changes $w_s-w_{s-1}=-\sigma_s c_s e_{j_s}\tr$ gives
\begin{equation}\label{eq:parity}
  \sum_{s=1}^t |c_s|
  \equiv \sum_{s=1}^t (-\sigma_s c_s)
  = \sum_{\ell=1}^L(w_t-w_0)e_\ell \equiv 0 \pmod 2 .
\end{equation}
Consequently Proposition~\ref{prop:stable-rotation-bound}'s proof gives
$N\le\sum_s|c_s|\le 2\lfloor S_t/2\rfloor$ even for $d_{\SAC}^\pm$.
For $t\le3$ the right side is at most $2$, excluding $P_3$. The two-slide increments and the initial path to $P_1$ give the matching upper bound $4$.
\end{proof}

We record the remaining questions and the limits of the method.
\begin{enumerate}
\item \emph{Exact integer minima and optimal additive constants for $P_N$ ($N\ge 1$).} Theorem~\ref{thm:commutator-ordinary} sandwiches $d_{\AC}(O_2,P_N)$ and $d_{\AC}^\pm(O_2,P_N)$ between $4\log_\varphi N-4\log_\varphi K_0$ and $4m+2\le 4\log_\varphi N+10$, alongside the small-$N$ cap $2\lceil N/2\rceil$. Determining a closed formula or polynomial-time algorithm for the exact integer values $d_{\AC}(O_2,P_N)$ and $d_{\SAC}(O_2,P_N)$ for arbitrary $N\ge 1$ given in binary remains open.
\item \emph{The sharp stable leading constant for $P_N$.} By Theorem~\ref{thm:commutator-stable} and Proposition~\ref{prop:stable-rotation-bound},
\[
2\le \liminf_{N\to\infty}\frac{d_{\SAC}(O_2,P_N)}{\log_\varphi N}\le \limsup_{N\to\infty}\frac{d_{\SAC}(O_2,P_N)}{\log_\varphi N}\le 4,
\]
and the same inequalities hold for $d_{\SAC}^\pm$. Whether the limit exists, and whether auxiliary isolated generators allow a leading constant strictly smaller than $4$, are unresolved. On the lower-bound side, Proposition~\ref{prop:ordinary-lower} relies essentially on two-dimensional unimodularity ($\det U_r=1$) to force nonhorizontal column slopes between horizontal visits into a single unit interval $[n_j,n_j+1]$; in padded rank $L\ge 3$ a nonhorizontal projection to the surviving two-plane need not form a unimodular basis. On the upper-bound side, trying to build $C^N$ by binary doubling on an auxiliary row $z$ runs into the noncommutativity of $z$ with $C$ and the prohibition $i\ne j$ against multiplying a row by itself.
\item \emph{Odd slide budgets for $Q(R)$.} By Proposition~\ref{prop:small-exact}(1), odd slide counts never occur under $d_{\AC}$ at rank two between identity-exponent states. Under $d_{\AC}^\pm$ or $d_{\SAC}^\pm$, odd slide counts $t=2m+1\ge 3$ are algebraically permissible (for example, in $B_2$ the signed permutation $\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$ is the product of the three transvections $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\bigr)$, and $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$), whereas for a budget of one slide Proposition~\ref{prop:two-ended-q} forces the maximum of $Q(R)$ over $E_R=I_r$ to be $0<1=B_1$. At an odd budget $t=2m+1$ with $S_t$ odd the parity constraint~\eqref{eq:parity} rules out $B_t$ even for $d_{\SAC}^\pm$. Indeed \eqref{eq:q-telescope} bounds $Q$ at exactly $t$ slides by $2\sum_s|c_s|\le 2S_t-2$, and smaller slide counts give at most $B_{t-1}<B_t$. The general odd-budget maximum for the enlarged metrics remains undetermined here.
\item \emph{Move-model boundaries.} Changing the operations changes which parts of the proof apply.
\begin{itemize}
\item \emph{Non-isolated elimination.} Substituting $z\mapsto w$ in surviving rows at no cost when a row is $zw^{-1}$ ($w$ free of $z$) invalidates the argument that a retired generator occurs nowhere else. This is different from move~(4+) of Lackenby~\cite[Section~2.1]{Lackenby2026}.
\item \emph{Ambient automorphisms.} Allowing every element of $\Aut(F_r)$ for free would allow $(x,y)\mapsto(xy,y)$, changing $Q$ from $0$ to $1$. This example also changes the exponent matrix and therefore says nothing by itself about the bounds for normalized endpoints.
\item \emph{Unit-cost normal-closure replacements.} Allowing a row to be multiplied in one step by an arbitrary element of the normal closure of the remaining rows carries $O_2=(x,y)$ to $P_N=(x[x,y]^N,y)$ in a single operation (since $[x,y]^N\in\langle\!\langle y\rangle\!\rangle_{F(x,y)}$).
\end{itemize}
\end{enumerate}

\section{Endpoint laws and total-variation contraction of random legal paths}\label{sec:random-paths}

We now deduce Theorem~\ref{thm:random-paths} and analyze its sharpness and domain hypotheses. Let $d\in\{d_{\AC},d_{\SAC},d_{\AC}^\pm,d_{\SAC}^\pm\}$ and let $\mathcal{S}$ be the countable space of marked states (or its zero-cost quotient by $d=0$, under the well-definedness convention preceding~\eqref{eq:tv-dobrushin}; note that $d$ descends unambiguously to the quotient because zero-cost connectors concatenate without adding slides).

\begin{lemma}\label{lem:dobrushin}
Let $\{K_R : R\in\mathcal{D}\}$ be a family of probability distributions on a countable set $\mathcal{S}$, indexed by a set $\mathcal{D}$ with $|\mathcal{D}|\ge 2$. Then $\eta_{\mathcal{D}}(K)=\sup_{R,U\in\mathcal{D}}\TV(K_R,K_U)$ equals the optimal total-variation contraction constant over all pairs of distinct discrete probability distributions $\mu,\nu$ supported on countable subsets of $\mathcal{D}$:
\begin{equation}\label{eq:dobrushin-opt}
\sup_{\mu\ne\nu}\frac{\TV(\mu K,\nu K)}{\TV(\mu,\nu)}=\eta_{\mathcal{D}}(K),
\end{equation}
where $(\mu K)(z)=\sum_{R\in\mathcal{D}}\mu(R)K_R(z)$.
\end{lemma}

\begin{proof}
Taking point masses $\mu=\delta_R$ and $\nu=\delta_U$ ($R\ne U$ in $\mathcal{D}$, so $\TV(\delta_R,\delta_U)=1$) shows that the left-hand side of~\eqref{eq:dobrushin-opt} is at least $\eta_{\mathcal{D}}(K)$. Conversely, let $\mu\ne\nu$ be discrete probability laws on $\mathcal{D}$, put $\gamma(R)=\min(\mu(R),\nu(R))$, and write $\mu'=\mu-\gamma$, $\nu'=\nu-\gamma$. Because $\sum_R(\mu(R)-\nu(R))=0$, the nonnegative measures $\mu'$ and $\nu'$ have equal positive total mass $\theta=\sum_R\mu'(R)=\sum_R\nu'(R)=\frac{1}{2}\sum_R|\mu(R)-\nu(R)|=\TV(\mu,\nu)>0$. Normalizing $\tilde{\mu}=\mu'/\theta$ and $\tilde{\nu}=\nu'/\theta$ gives probability laws satisfying $\mu K-\nu K=\theta(\tilde{\mu}K-\tilde{\nu}K)=\theta\sum_{R,U\in\mathcal{D}}\tilde{\mu}(R)\tilde{\nu}(U)(K_R-K_U)$. By the triangle inequality in $\ell^1(\mathcal{S})$,
\[
\TV(\mu K,\nu K)\le \theta\sum_{R,U\in\mathcal{D}}\tilde{\mu}(R)\tilde{\nu}(U)\TV(K_R,K_U)\le \eta_{\mathcal{D}}(K)\,\TV(\mu,\nu),
\]
extending the finite-alphabet identity in~\cite[equation~(2)]{Grosse2026}. For historical context see Dobrushin~\cite{Dobrushin1956}.
\end{proof}

\begin{proposition}\label{prop:anchor-tail}
Fix $d\in\{d_{\AC},d_{\SAC},d_{\AC}^\pm,d_{\SAC}^\pm\}$, a randomized legal path rule with almost surely finite slide counts $T_U$ and endpoint laws $K_U$ on $\mathcal{S}$, an anchor $O\in\mathcal{D}$, an input $R\in\mathcal{D}$ in the $d$-component of $O$, an integer $c\ge 0$, and any integer $b\le d(O,R)$. Then
\begin{equation}\label{eq:ball-test}
\mathbb{P}(T_R\ge b-c)\ge 1-\TV(K_O,K_R)-\mathbb{P}(T_O>c).
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathcal{B}_c=\{Z\in\mathcal{S} : d(O,Z)\le c\}$ be the closed $d$-ball of radius $c$ around $O$ (compare the two-point testing method of Le~Cam~\cite{LeCam1973} and its interactive analogue in~\cite[Theorem~4]{Bongole2026}). Every legal path starting at $O$ of slide count $T_O\le c$ terminates inside $\mathcal{B}_c$, so $K_O(\mathcal{B}_c)\ge\mathbb{P}(T_O\le c)=1-\mathbb{P}(T_O>c)$. By~\eqref{eq:tv-dobrushin},
\[
K_R(\mathcal{B}_c)\ge K_O(\mathcal{B}_c)-\TV(K_O,K_R)\ge 1-\TV(K_O,K_R)-\mathbb{P}(T_O>c).
\]
On the other hand, for every terminal state $Z\in\mathcal{B}_c$, symmetry and the triangle inequality for $d$ give $d(R,Z)\ge d(O,R)-d(O,Z)\ge b-c$. Because any legal path starting at $R$ and terminating at $Z$ uses at least $d(R,Z)$ slides, the event $\{\text{endpoint from }R\text{ lies in }\mathcal{B}_c\}$ is contained in $\{T_R\ge b-c\}$, proving~\eqref{eq:ball-test}.
\end{proof}

\begin{remark}\label{rem:random-endpoint-exponents}
Crucially, Proposition~\ref{prop:anchor-tail} applies the identity-exponent bounds of Sections~\ref{sec:extremum} and~\ref{sec:commutator-costs} \emph{only} to lower-bound the deterministic distance $d(O,R)$ between the two input states $O$ and $R$; the random endpoint $Z$ sampled from $K_O$ or $K_R$ need satisfy no extra condition on its exponent matrix or rank beyond legal reachability.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:random-paths}]
For~(1), given any integer $c\ge 0$, choose $R\in\mathcal{D}$ in the $d$-component of $O$ with $d(O,R)\ge 2c+1$ and apply Proposition~\ref{prop:anchor-tail} with $b=2c+1$:
\[
\begin{aligned}
\sup_{U\in\mathcal{D}}\mathbb{P}(T_U>c)\ge \mathbb{P}(T_R\ge c+1)
&\ge 1-\TV(K_O,K_R)-\mathbb{P}(T_O>c)\\
&\ge 1-\eta_{\mathcal{D}}(K)-\mathbb{P}(T_O>c).
\end{aligned}
\]
Since $T_O<\infty$ almost surely, $\lim_{c\to\infty}\mathbb{P}(T_O>c)=0$; since $\sup_{U\in\mathcal{D}}\mathbb{P}(T_U>c)$ is nonincreasing in $c$, its limit as $c\to\infty$ exists and is at least $1-\eta_{\mathcal{D}}(K)$, proving~\eqref{eq:asymp-dobrushin} (and $\eta_{\mathcal{D}}(K)=1$ whenever that limit vanishes). Sharpness of $1-\eta$ is proved in Proposition~\ref{prop:tv-sharpness}(1) below.

For~(2), take $O=O_2$. By Theorem~\ref{thm:cyclic-extremum}, $d(O_2,A_m)=2m$ for all $m\ge 1$ and all four metrics $d$. By Theorems~\ref{thm:commutator-ordinary} and~\ref{thm:commutator-stable}, for all $N\ge 1$ we have $d(O_2,P_N)\ge\max\{2,b_N^\circ\}$ under $d\in\{d_{\SAC},d_{\SAC}^\pm\}$ and $d(O_2,P_N)\ge\max\{2,b_N^\circ,\lceil 4\log_\varphi(N/K_0)\rceil\}$ under $d\in\{d_{\AC},d_{\AC}^\pm\}$ (and trivially $d(O_2,O_2)=0=b(O_2)$, where $\mathbb{P}(T_{O_2}\ge -c)=1\ge 1-\eta-\delta$). Substituting these admissible lower bounds $b(R)\le d(O_2,R)$ and $\mathbb{P}(T_{O_2}>c)\le\delta$, $\TV(K_{O_2},K_R)\le\eta$ into~\eqref{eq:ball-test} yields~\eqref{eq:uniform-family-tail} simultaneously across the entire family.
\end{proof}

We close this section by collecting the sharpness witnesses, power-iteration subtleties, and promise-level equivalence surrounding Theorem~\ref{thm:random-paths}.

\begin{proposition}\label{prop:tv-sharpness}
\begin{enumerate}
\item \emph{Sharpness of $1-\eta$.} Fix $\eta\in[0,1]$ and $\mathcal{D}_A=\{O_2\}\cup\{A_m : m\ge 1\}$. Let the rule hold at $O_2$ ($T_{O_2}=0$, $K_{O_2}=\delta_{O_2}$) and, on each $A_m$ ($m\ge 1$), hold at $A_m$ with probability $\eta$ ($0$ slides) and traverse the reverse of Table~\ref{tab:am-cuts} to $O_2$ with probability $1-\eta$ ($2m$ slides). Then $\eta_{\mathcal{D}_A}(K)=\eta$ and $\mathbb{P}(T_{A_m}=2m)=1-\eta$ for every $m\ge 1$.
\item \emph{Bounded mean and pairwise overlap with $\eta_{\mathcal{D}}(K)=1$.} If on $A_m$ ($m\ge 1$) one instead traverses the $2m$-slide reverse path to $O_2$ with probability $1/(m+1)$ and holds at $A_m$ with probability $m/(m+1)$ (holding at $O_2$), then $\mathbb{E}[T_{A_m}]=2m/(m+1)<2$ for all $m$ (so $\{T_R : R\in\mathcal{D}_A\}$ is uniformly tight) and every pair $R,U\in\mathcal{D}_A$ overlaps positively at $O_2$ ($\TV(K_R,K_U)<1$), yet $\TV(K_{O_2},K_{A_m})=m/(m+1)\to 1$ and $\eta_{\mathcal{D}_A}(K)=1$.
\item \emph{Necessity of weak inequality in~\eqref{eq:ball-test}.} Replacing $\mathbb{P}(T_R\ge b-c)$ by $\mathbb{P}(T_R>b-c)$ in~\eqref{eq:ball-test} fails at the boundary: for $R=O_2$ and $b=c=0$ under the deterministic hold rule $T_{O_2}=0$, the right-hand side of~\eqref{eq:ball-test} is $1-0-0=1$ whereas $\mathbb{P}(T_{O_2}>0)=0$.
\item \emph{Iterating a legal kernel.} Let $K$ be induced by a time-homogeneous legal path rule, sampled afresh at each step, on an invariant state domain $\mathcal{C}$ (such as the entire $d$-component of $O_2$). If the single-step slide counts are uniformly tight on $\mathcal{C}$, then for every fixed integer $k\ge 1$ the $k$-step cumulative slide count $T_R^{(k)}$ satisfies $\sup_{R\in\mathcal{C}}\mathbb{P}(T_R^{(k)}>kc)\le k\sup_{U\in\mathcal{C}}\mathbb{P}(T_U>c)$, so the cumulative counts are uniformly tight. If $\mathcal C$ contains states at arbitrarily large finite distance from one of its members, then $\eta_{\mathcal{C}}(K^k)=1$. Uniform tightness on $\mathcal{D}_P=\{O_2\}\cup\{P_N : N\ge 1\}$ alone does not pass to $K^2$ on marked states: the deterministic marked-state kernel that inverts row~$2$ of each $P_N=(x C^N,y)$ ($N\ge 1$) to $P_N^-=(x C^N,y^{-1})$ at cost $0$, carries each $P_N^-$ back to $P_N$ and then along the reverse ordinary path to $O_2$, and holds on all other marked states has $T_R=0$ identically on $\mathcal{D}_P$, yet $(K^2)_R=\delta_{O_2}$ for all $R\in\mathcal{D}_P$ ($\eta_{\mathcal{D}_P}(K^2)=0$).
\item \emph{Universal overlap on the full normal-generation promise.} Fix $r\ge 2$, let $\mathcal{N}_r\subset F(X)^r$ be the set of all $r$-tuples normally generating $F(X)$, and take $d\in\{d_{\AC},d_{\SAC}\}$. Existence of a randomized legal path rule under $d$ with almost surely finite slide counts satisfying $\TV(K_{O_r},K_R)<1$ for every $R\in\mathcal{N}_r$ is logically equivalent to universal $d$-reachability of $O_r$ from every $R\in\mathcal{N}_r$ (the rank-$r$ ordinary Andrews--Curtis conjecture when $d=d_{\AC}$, or its isolated-stabilization counterpart on $r$-tuples when $d=d_{\SAC}$).
\end{enumerate}
\end{proposition}

\begin{proof}
Items~(1)--(3) follow by direct calculation of discrete masses (noting in~(1) that the $A_m$ lie at distinct positive distances $2m$ from $O_2$ even on the quotient, so $\TV(K_{A_m},K_{A_{m'}})=\eta$ for $m\ne m'$ and $\TV(K_{O_2},K_{A_m})=\eta$). In~(4), if $T_R^{(k)}=S_1+\dots+S_k$ is the sum of the $k$ step slide counts from $X_0=R,X_1,\dots,X_{k-1}\in\mathcal{C}$, then $\{T_R^{(k)}>kc\}\subseteq\bigcup_{j=1}^k\{S_j>c\}$, and conditioning step $j$ on $X_{j-1}\in\mathcal{C}$ bounds $\mathbb{P}(S_j>c)$ by $\sup_{U\in\mathcal{C}}\mathbb{P}(T_U>c)$. Applying Theorem~\ref{thm:random-paths}(1) to the concatenated rule proves the assertion about the coefficient under the stated unboundedness hypothesis. Invariance alone would be insufficient. On $\{O_2,P_1\}$, returning both states to $O_2$ costs at most two slides and gives coefficient zero. In the example on marked states, $P_N^-\notin\mathcal{D}_P$ because $E_{P_N^-}=\mathrm{diag}(1,-1)\ne I_2$, and the second step from $P_N$ returns to $O_2$. Its total cost is at least $b_N^\circ$, so these counts fail uniform tightness. This particular rule distinguishes zero-cost equivalent states and does not define a kernel on their classes. In~(5), if $\TV(K_{O_r},K_R)<1$ on the countable set $\mathcal{S}$, then $K_{O_r}$ and $K_R$ share strictly positive probability mass at some common state $Z\in\mathcal{S}$, so concatenating a finite legal path $R\to Z$ with the reversal of a finite legal path $O_r\to Z$ (inserting a free connector for a quotient endpoint) proves $d(O_r,R)<\infty$; conversely, if $d(O_r,R)<\infty$ for every $R\in\mathcal{N}_r$, enumeration of finite binary codes for paths by increasing code length and then lexicographically (after numbering the countable alphabet) finds a finite legal path $R\to O_r$ for every $R\in\mathcal{N}_r$, giving $K_R=\delta_{O_r}$ and $\TV(K_{O_r},K_R)=0$.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

The following finite regressions supplement the proofs. They use freely reduced words, with capitals denoting inverses. A stack removes adjacent inverse pairs as letters are read, and deleting inverse pairs at the two ends gives cyclic reduction. The program uses Python~3.12.3 with integer and rational arithmetic for word counts, matrix coefficients, slopes and probability laws. It uses floating point for numerical estimates involving logarithms or powers of $\varphi$.
\begin{enumerate}
\item \emph{Turns.} Starting from the empty word, extend by each letter except the inverse of the last one. For $q_{xy}$ the $161$ words up to length four on two generators and $187$ words up to length three on three generators give $25{,}921$ and $34{,}969$ ordered pairs. The five defect frequencies in order from $-2$ to $2$ are $(430,5084,14893,5084,430)$ and $(26,3792,27333,3792,26)$. We checked the singleton signs and linear bounds. On the two-generator sample we also checked the rotation estimates and all eight signed permutations.
\item \emph{Extrema and coefficients.} We replayed Table~\ref{tab:am-cuts} and its inverse for $1\le m\le10$, including forward replay with an idle third row. For each product we checked the actual conjugates and the two defect signs and magnitudes. Of $21{,}844$ rank-two signed transvection strings of lengths one through seven and $22{,}620$ rank-three strings of lengths one through four, $1{,}112$ and $348$ have signed permutation endpoints. On these we checked the bounds for $c_s$ and evenness of $\sum_s|c_s|$. At saturation we checked the incompatible signs on untouched singletons.
\item \emph{Powers, blocks and lifetimes.} We replayed both directions of the $4m+2$ construction for $1\le N\le40$ and $N=54$, $55$, $88$, $89$, $143$, $144$, $232$, $233$ and $377$, and the short construction for $0\le N\le30$. The checks include $\Sigma(h)$ for $0\le h\le80$. Enumerating the four possible signed column additions at each step for lengths one through eight gives $3{,}940$ walks ending at signed permutations and $17{,}498$ horizontal blocks. We checked the slope intervals and the retained sums on each half for $\lambda_j$ and on the whole block for $\beta$. For each $0\le n\le24$, we added a singleton, exchanged it with the original $x$ by three products, deleted the isolated $x$, reintroduced its name for a new lifetime and built $x[x,y]^n$ using this new letter. Three more products exchanged the two slots before deleting the auxiliary singleton. We checked isolation at each deletion. Using the auxiliary letter in the commutator instead would make the last deletion illegal for $n>0$.
\item \emph{Controls and probabilities.} The respective row maxima of the absolute counts are $(1,2)$ on both $(\mathtt{XXYYYYYxyyyy},\allowbreak\mathtt{XYYYXXY})$ and $(\mathtt{YYXyXYx},\allowbreak\mathtt{YXyXYxYXyx})$, and $(1,1)$ on $(x^n y^{-n-1},xyx y^{-1}x^{-1}y^{-1})$ for $n=2,3$. These counts alone do not decide reachability. For~\eqref{eq:ball-test} take the path graph on $0,1,2,3$, inputs $0,3$, $b=3$ and terminal laws with probabilities in thirds. Using shortest paths, the $20^2$ ordered pairs of laws and $c=0,1,2,3$ give $1{,}600$ successful tests. We also checked finite instances of the hold and return examples.
\end{enumerate}

These computations are supplementary. No machine verification of the all-parameter proofs is claimed.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}